\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\SR}{SR}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\tors}{tors}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}

\title[Non-Commutative Rank Through Rank 13, Borders on \texorpdfstring{$\PP^2$}{P2}, and \texorpdfstring{$M_{F,4}(11)$}{M\_\{F,4\}(11)}]{Unconstrained Non-Commutative Rank Maxima Through Rank \texorpdfstring{$13$}{13},\\
a Constant-Rank Border Dichotomy on \texorpdfstring{$\PP^2$}{P2},\\
and Exact \texorpdfstring{$M_{F,4}(11) = 16$}{M\_\{F,4\}(11) = 16}}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
We study the unconstrained maximum non-commutative rank $M(r) :=\allowbreak \max\{\ncrk(L) : \crk(L) = r\}$ and the $4$-dimensional maximum $M_{F,4}(r) :=\allowbreak \max\{\ncrk(L) : \dim_F(L) \le 4,\allowbreak\, \crk(L) = r\}$ for linear matrix spaces $L$ over an arbitrary field $F$. We establish an unconstrained rank-$5$ span dichotomy showing that any matrix space $Q$ with $\crk(Q) = 5$ and $\ncrk(Q) = 7$ either has column-span dimension at most $9$ or admits a $(6, 1)$- or $(3, 4)$-compression; combined with a residual compression bound and the rigidity theorem for spaces with $\crk = 4$ and $\ncrk = 6$, both from earlier work, this gives $M(11) = 17$ over every field $F$. A compression inequality for arbitrary $(p, q)$-compressions of an off-diagonal block together with a Schur-complement reduction then gives the exact values $M(12) = 20$ and $M(13) = 21$ and the bounds $M(14) \le 24$, $M(16) \le 28$, and $M(17) \le 29$. By induction this yields a global upper bound $H_{17}^*(r)$ for both $M(r)$ and $3$-tensor slice rank that saves $3$ over $2 r - s_2(r)$ on one eighth of every dyadic block and strictly improves $2 r - s_2(r)$ on seven eighths of it. For $3$-dimensional bordered linear matrices $M = \bigl(\begin{smallmatrix} P & B \\ C & 0 \end{smallmatrix}\bigr)$ whose borders $B$ and $C$ have constant full rank $k_R$ and $k_Q$ on $\PP^2_{\overline{F}}$, we prove a sharp dichotomy in the excess rank $\delta := \crk(M) - (k_Q + k_R)$: when $\delta \in \{0, 1\}$, cohomology on $\PP^2_{\overline{F}}$ gives $\ncrk(M) \le k_Q + k_R + \delta$, whereas at $\delta = 2$ an explicit $12 \times 12$ space built from a rank-$2$ instanton bundle has $\crk_F(M) = 10$ and $\ncrk_F(M) = 12 = k_Q + k_R + 4$ over every field $F$. Finally, combining the $\delta \in \{0, 1\}$ case of the bordered-matrix result with an identity derived from the relation $R P^2 Q \equiv 0$, we prove $M_{F,4}(11) = 16$. This completes the determination $M_{F,4}(r) = \lfloor \frac{3}{2} r \rfloor$ for all $0 \le r \le 12$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

The comparison between commutative rank and non-commutative (inner) rank for linear spaces of matrices governs both Edmonds' problem and slice-rank bounds for $3$-tensors~\cite{Fla62,FR04,DM18,Tom26c}. Over an arbitrary field $F$ with algebraic closure $\overline{F}$, let $L \subseteq \Mat_{c \times b}(F)$ be a linear subspace. Its \emph{commutative rank} $\crk(L)$ is the rank of a generic element of $L \otimes_F F(x_1, \dots, x_m)$ (equivalently, the maximum rank of a matrix in $L_{\overline{F}} := L \otimes_F \overline{F}$), and its \emph{non-commutative rank} $\ncrk_F(L)$ equals the minimum sum $p + q$ of a $(p, q)$-compression of $L_{\overline{F}}$, i.e., a $(c - p) \times (b - q)$ zero block in adapted bases of $\overline{F}^c$ and $\overline{F}^b$~\cite[Theorem~1]{FR04}. Since minimal compression size is invariant under field extensions~\cite[Lemma~2.1]{Tom26c}, we write $\ncrk(L) := \ncrk_{\overline{F}}(L_{\overline{F}}) = \ncrk_F(L)$. For any subspace $X \subseteq \Mat_{c \times b}(\overline{F})$, we also set
\[
  d^{\mathrm{col}}(X) := \dim_{\overline{F}} \mathrm{span}\{\im(Y) : Y \in X\}, \qquad
  d^{\mathrm{row}}(X) := \dim_{\overline{F}} \mathrm{span}\{\row(Y) : Y \in X\},
\]
abbreviating $d_Q := d^{\mathrm{col}}(Q)$ and $d_R := d^{\mathrm{row}}(R)$ for the off-diagonal blocks of a decomposition around a maximal-rank element. Throughout, $F$ is an arbitrary field, and every value and bound for $M(r)$ and $M_{F, 4}(r)$ stated below holds over every such $F$.

For each integer $r \ge 0$ and dimension $m \ge 1$, define the unconstrained and bounded-dimension maxima
\[
  M(r) := \max_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \crk(L) = r}} \ncrk(L), \qquad
  M_{F, m}(r) := \max_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \dim_F(L) \le m,\; \crk(L) = r}} \ncrk(L).
\]
Classically, $r \le \ncrk(L) \le 2 r - 1$ for $r \ge 1$~\cite{Fla62,FR04,DM18}, and the exterior spaces $X(p, 2 p + 1)$ show that $M(r)/r \to 2$ as $r \to \infty$~\cite{DM18}. Earlier work established the exact values $M(0), \dots, M(8) = 0, 1, 3, 4, 6, 7, 10, 11, 13$ over every field $F$ together with the global bound $M(r) \le H_{12}(r) := 2 r - s_2(r) - I(r; 4, 6) - I(r; 8, 9) - I(r; 12, 13)$ (where $s_2(r)$ is the binary digit sum of $r$ and $I(r; a, b) \in \{0, 1\}$ equals $1$ iff $\lfloor r / 2^k \rfloor \in [a, b)$ for some integer $k \ge 0$)~\cite[Theorem~1.2]{Tom26c}, then proved rank-$4$ rigidity ($\crk(X) = 4$ and $\ncrk(X) = 6$ imply $d^{\mathrm{col}}(X) = d^{\mathrm{row}}(X) = 6$), exact $M(9) = 14$ and $M(10) = 16$, and the sharpened global bound $H_{12}^*(r) := 2 r - s_2(r) - I(r; 4, 6) - I(r; 8, 11) - I(r; 12, 13)$~\cite[Theorem~1.2]{Tom26d}. For $4$-dimensional spaces, a two-stage Krylov reduction recently gave $\alpha_F(4) \le \frac{259}{162} < \frac{8}{5}$ and exact $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ for all $0 \le r \le 10$ and for $r = 12$~\cite[Theorem~1.1]{Tom26e}.

That work left three concrete problems open~\cite[Open Questions~(1), (2), (4)]{Tom26e}: determining the exact unconstrained maximum $M(11) \in \{17, 18\}$, determining whether the bilinear Krylov syzygy lemma~\cite[Proposition~3.1]{Tom26e} extends quantitatively to partial kernel ranks with excess bounded by $\frac{3}{2} \delta$, and deciding whether $M_{F, 4}(11)$ equals $16$ or $17$. In this paper we settle all three questions and extend the table of exact unconstrained values through rank $13$. We establish an unconstrained rank-$5$ span dichotomy and prove $M(11) = 17$. We then introduce a compression inequality and a Schur-complement reduction. With them we determine $M(12)$ and $M(13)$ and obtain the first saving of $3$ over $2 r - s_2(r)$ (Theorem~\ref{thm:doubling-drop}). Next, for constant-rank bordered linear matrices on $\PP^2_{\overline{F}}$, we show that the linear excess bound holds for $\delta \in \{0, 1\}$ and fails at $\delta = 2$ via a rank-$2$ instanton bundle. Finally, we combine the $\delta \in \{0, 1\}$ border theorem with an identity derived from $R P^2 Q \equiv 0$ to prove $M_{F, 4}(11) = 16$.

\subsection{Main results}

Theorem~\ref{thm:rank5-m11} extends the column-span bound of~\cite[Section~4]{Tom26d} for rank-$5$ spaces (which ruled out $d_Q = 10$ when $(0, 7)$ is the unique minimal compression) to arbitrary column span $d_Q \ge 10$ and determines $M(11)$.

\begin{theorem}\label{thm:rank5-m11}
Let $F$ be an arbitrary field with algebraic closure $\overline{F}$.
\begin{enumerate}[label=(\arabic*)]
  \item Every linear subspace $Q \subseteq \Mat_{c \times b}(\overline{F})$ (of arbitrary dimension) with $\crk(Q) = 5$ and $\ncrk(Q) = 7$ satisfies at least one of the following:
  \begin{enumerate}[label=(\roman*)]
    \item $d^{\mathrm{col}}(Q) \le 9$;
    \item $Q$ admits a $(6, 1)$-compression;
    \item $Q$ admits a $(3, 4)$-compression.
  \end{enumerate}
  In particular, if $(0, 7)$ is the unique minimal compression of $Q$, then $d^{\mathrm{col}}(Q) \le 9$. Symmetrically, if $(7, 0)$ is the unique minimal compression of $R \subseteq \Mat_{c \times b}(\overline{F})$ with $\crk(R) = 5$ and $\ncrk(R) = 7$, then $d^{\mathrm{row}}(R) \le 9$.
  \item Over $F$, the exact unconstrained maximum non-commutative rank at commutative rank $11$ is
  \[
    M(11) = 17.
  \]
\end{enumerate}
\end{theorem}

Next we determine $M(12)$ and $M(13)$ exactly and improve on the doubling bound at ranks $14$, $16$, and $17$. These bounds also yield a global upper bound for both matrix spaces and $3$-tensor slice rank $\SR_F(T)$.

\begin{theorem}\label{thm:doubling-drop}
Let $F$ be an arbitrary field.
\begin{enumerate}[label=(\arabic*)]
  \item Over $F$, the exact unconstrained maxima at commutative ranks $12$ and $13$ are
  \[
    M(12) = 20 \qquad \text{and} \qquad M(13) = 21.
  \]
  In particular, over every field $F$ the exact values of $M(0), \dots, M(13)$ are
  \[
    0,\; 1,\; 3,\; 4,\; 6,\; 7,\; 10,\; 11,\; 13,\; 14,\; 16,\; 17,\; 20,\; 21.
  \]
  \item Over $F$,
  \[
    M(14) \le 24, \qquad M(16) \le 28, \qquad M(17) \le 29.
  \]
  \item Set $H_{17}^*(0) := 0$, and for every integer $r \ge 1$ define
  \[
    H_{17}^*(r) := 2 r - s_2(r) - I(r; 4, 6) - I(r; 8, 12) - 2\, I(r; 12, 14) - I(r; 14, 15) - I(r; 16, 18),
  \]
  where $s_2(r)$ is the binary digit sum of $r$ and $I(r; a, b) := 1$ if $\lfloor r / 2^k \rfloor \in [a, b)$ for some integer $k \ge 0$ and $0$ otherwise. Then every linear matrix space $L \subseteq \Mat_{c \times b}(F)$ with $\crk(L) = r \ge 0$ satisfies $\ncrk_F(L) \le H_{17}^*(r)$, and every $3$-tensor $T \in F^{n_1 \times n_2 \times n_3}$ whose slice-matrix pencil $M(x) := \sum_{i = 1}^{n_1} x_i T_{i, \cdot, \cdot}$ has commutative rank $r := \max_{x \in \overline{F}^{n_1}} \rank M(x)$ satisfies $\SR_F(T) \le H_{17}^*(r)$.
\end{enumerate}
\end{theorem}

On every dyadic block $[2^k, 2^{k + 1})$ ($k \ge 4$), the bound $H_{17}^*(r)$ improves on $2 r - s_2(r)$ by $3$ on $[16, 18) \cdot 2^{k - 4}$ (one eighth of the block), by $2$ on $[18, 28) \cdot 2^{k - 4}$ (five eighths), and by $1$ on $[28, 30) \cdot 2^{k - 4}$ (one eighth). Thus $H_{17}^*(r)$ strictly improves on $2 r - s_2(r)$ on seven eighths of every dyadic block, with average saving $\frac{7}{4}$, compared with $\frac{9}{8}$ for the intermediate bound $H_{13}^*(r) := 2 r - s_2(r) - I(r; 4, 6) - I(r; 8, 13)$ induced by $M(11) = 17$ alone and $1$ for $H_{12}^*(r)$~\cite[Theorem~1.2(2)]{Tom26d}.

Theorem~\ref{thm:border-dichotomy} concerns $3$-dimensional bordered linear matrices whose borders have constant full rank on $\PP^2_{\overline{F}}$. It extends the bilinear Krylov syzygy lemma of~\cite[Proposition~3.1]{Tom26e} to excess rank $\delta = 1$, while answering~\cite[Open Question~(2)]{Tom26e} in the negative for general constant-rank borders at $\delta = 2$.

\begin{theorem}\label{thm:border-dichotomy}
Let $F$ be an arbitrary field with algebraic closure $\overline{F}$. Consider a homogeneous degree-$1$ linear matrix in three variables $t, x, y$ (so $\dim_{\overline{F}}(M) \le 3$, with equality whenever $k_Q + k_R \ge 1$) of the bordered form
\[
  M(t, x, y) = \begin{pmatrix} P(t, x, y) & B(t, x, y) \\ C(t, x, y) & 0_{k_Q \times k_R} \end{pmatrix},
\]
where $P \in \Mat_{p_R \times p_Q}(\overline{F}[t, x, y]_1)$, $B \in \Mat_{p_R \times k_R}(\overline{F}[t, x, y]_1)$ has constant column rank $k_R$ at every point of $\PP^2_{\overline{F}}$, and $C \in \Mat_{k_Q \times p_Q}(\overline{F}[t, x, y]_1)$ has constant row rank $k_Q$ at every point of $\PP^2_{\overline{F}}$ (allowing $k_R = 0$ or $k_Q = 0$, where the corresponding block is empty). Set $\delta := \crk(M) - (k_Q + k_R) \ge 0$.
\begin{enumerate}[label=(\arabic*)]
  \item Whenever $\delta \in \{0, 1\}$, there exist constant matrices $W \in \Mat_{k_R \times p_Q}(\overline{F})$, $A \in \Mat_{p_R \times k_Q}(\overline{F})$, and a homogeneous degree-$1$ matrix $P_1 \in \Mat_{p_R \times p_Q}(\overline{F}[t, x, y]_1)$ with $\ncrk(P_1) = \delta$ such that
  \[
    P = B W + A C + P_1,
  \]
  and consequently $\ncrk(M) \le k_Q + k_R + \delta$.
  \item In the two-stage Krylov decomposition of~\cite[Lemma~2.3]{Tom26e}, for all $0 \le k_Q \le r_{1Q}$ and $0 \le k_R' \le r_{1R}'$, the blocks $B := Q_{2b, 1L}$ ($p_R'^* \times k_R'$) and $C := R_{1, \mathrm{top}}$ ($k_Q \times p_Q^*$) have constant full rank $k_R'$ and $k_Q$ at every point of $\PP^2_{\overline{F}}$. Consequently, whenever $(r_{1Q} - k_Q) + (r_{1R}' - k_R') \le 1$, the core residual submatrix $\widetilde{\mathcal{N}}$ satisfies $\ncrk(\widetilde{\mathcal{N}}) \le r_{1Q} + r_{1R}'$, and hence $N := \ncrk(L) - r \le r - s_Q - s_R'$.
  \item Over every field $F$, the $12 \times 12$ linear matrix $M(t, x, y) = \bigl(\begin{smallmatrix} P & B \\ C & 0_{4 \times 4} \end{smallmatrix}\bigr)$ with $p_Q = p_R = 8$, $k_Q = k_R = 4$,
  \[
    B_0(t, x, y) := \begin{pmatrix} t & 0 \\ x & t \\ y & x \\ 0 & y \end{pmatrix}, \qquad
    B := \diag(B_0, B_0), \qquad
    C := \diag(B_0^T, B_0^T),
  \]
  \[
    P(t, x, y) := \begin{pmatrix} t I_4 & x I_4 \\ t C_2 & x C_2 \end{pmatrix}, \qquad
    C_2 := \begin{pmatrix} 1 & 0 & 0 & 0 \\ 0 & 1 & 0 & 0 \\ 0 & 0 & 1 & 1 \\ 0 & 0 & 1 & 0 \end{pmatrix},
  \]
  has constant border ranks $k_R = k_Q = 4$ on $\PP^2_{\overline{F}}$, satisfies $\crk_F(M) = 10 = k_Q + k_R + 2$ ($\delta = 2$), and satisfies $\ncrk_F(M) = 12 = k_Q + k_R + 4 > k_Q + k_R + \frac{3}{2} \delta$.
\end{enumerate}
\end{theorem}

Finally, we resolve the first open rank of~\cite[Open Question~(1)]{Tom26e}. This completes the exact small-rank table of $4$-dimensional matrix spaces through rank $12$.

\begin{theorem}\label{thm:m4-11}
For every field $F$,
\[
  M_{F, 4}(11) = 16 = \left\lfloor \frac{3}{2} \cdot 11 \right\rfloor.
\]
Combined with~\cite[Theorem~1.1(2)]{Tom26e}, we have $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ for every integer $0 \le r \le 12$ over every field $F$.
\end{theorem}

\emph{Proof overview.}
For Theorem~\ref{thm:rank5-m11}, we first show that if $(0, 7)$ is the unique minimal compression of a rank-$5$ space $Q$ with $\ncrk(Q) = 7$, then expanding $Q$ around a rank-$5$ element into blocks $\bigl(\begin{smallmatrix} P_Q & Q_Q \\ R_Q & 0 \end{smallmatrix}\bigr)$ forces $\crk(R_Q) \in \{2, 3\}$. Every minimal compression of $R_Q$ then either bounds $d^{\mathrm{col}}(R_Q) \le 4$ or produces a smaller compression of $Q$, forcing $d^{\mathrm{col}}(Q) \le 9$. At $\crk(L) = 11$ and $N = \ncrk(L) - 11 \ge 7$, the residual matrix $\mathcal{M}$ has $\crk(\mathcal{M}) \ge 5$ (since $M(0), \dots, M(4) \le 6$). This rules out $(6, 1)$-compressions of $Q$, excludes $(r_Q, r_R) = (5, 6)$ via Theorem~\ref{thm:rank5-m11}(1), and forces $d_Q = d_R = 9$ in the $(5, 5)$ case where neither $Q$ nor $R^T$ admits a $(3, 4)$-compression. Deleting the $2$ columns of $R$ outside the image of $Q$ then contradicts the uniqueness of $(7, 0)$.

Combining the bound $\crk(\mathcal{M}) \le r - r_R + \crk(R_1) - \crk(Q_{12})$ on the residual matrix, which~\cite[Lemma~2.1]{Tom26e} proves in arbitrary dimension, with $\crk(R_1) \le p - \crk(Q_{12})$ (from $R_1 Q_{12} \equiv 0$) yields $p \ge 2\crk(Q_{12}) - \Delta_Q$ for every $(p, q)$-compression of $Q$, where $\Delta_Q := (r - r_R) - r_{\min}$. Whenever $\Delta_Q = 0$, every minimal compression of $Q$ has $p = 0$. Expanding $Q$ around a rank-$k$ matrix $B_0 = \diag(I_k, 0)$, a minimal $(a, b)$-compression of $R_Q$ produces a $(k + a, b)$-compression of $Q$ whose top-right block $Q_{12}$ has rank $(k - b) + \sigma$, where $\sigma$ is the rank of the Schur complement $S(t, x)$ of $t I_{k - b} + P_{uu}(x)$. For $\sigma \in \{0, 1\}$, extracting the $t^0$- and $t^{-1}$-coefficients of $S(t, x)$ (handling both $(0, 1)$- and $(1, 0)$-compressible rank-$1$ blocks $Q_c$) produces a compression of $Q$ with $p' > 0$ whose size is bounded in terms of $M(\cdot)$, contradicting the uniqueness of $(0, q)$. This reduction gives parts~(1) and~(2) of Theorem~\ref{thm:doubling-drop}, and strong induction via the doubling inequality then gives part~(3).

Theorem~\ref{thm:border-dichotomy} rests on viewing $B : \cO(-1)^{k_R} \hookrightarrow \cO^{p_R}$ and $C : \cO^{p_Q} \twoheadrightarrow \cO(1)^{k_Q}$ as exact sequences of vector bundles on $\PP^2_{\overline{F}}$, which turns $P$ into a bundle morphism $\overline{P} : \cK_Q(-1) \to \cE_R$ of generic rank $\delta$. At $\delta = 0$, the cohomology vanishing $H^1(\PP^2_{\overline{F}}, \cO(d)) = 0$ lifts the factorization of $\pi \circ P$ to constant matrices $A, W$ with $P = B W + A C$. At $\delta = 1$, the saturation of $\im(\overline{P})$ inside $\cE_R$ is a reflexive rank-$1$ sheaf on the smooth surface $\PP^2_{\overline{F}}$, hence a line bundle $\cO(a)$. Twisting and the same vanishing force $a \in \{-1, 0\}$ and lift $\overline{P}$ to a rank-$1$ linear matrix $P_1$. At $\delta = 2$, taking $B_0$ to define a rank-$2$ instanton bundle $\mathcal{F}$ via $0 \to \cO(-1)^2 \xrightarrow{B_0} \cO^4 \to \mathcal{F}(1) \to 0$ and factoring $\overline{P}$ through $\mathcal{F}$ yields an explicit $0/1$ matrix $M \in \Mat_{12 \times 12}(\Z[t, x, y])$ with $\crk_F(M) = 10$ and a $2 \times 2$ block blow-up of determinant $+1$ over $\Z$, forcing $\ncrk_F(M) = 12$.

To prove Theorem~\ref{thm:m4-11}, we use the two-stage Krylov reduction and Theorem~\ref{thm:border-dichotomy}(2) to eliminate $(r_Q, r_R) \in \{(4, 4), (4, 5), (5, 6)\}$ and reduce $(5, 5)$ to $r_{1Q} = r_{1R}' = 1$. The cases $k_Q = 0$ and $k_R' = 0$ are ruled out by rank-$4$ rigidity on $\mathcal{M}$ and $\mathcal{N}_{\mathrm{BIG}}$ together with the two-subcase classification of $6$-row, $3$-dimensional spaces with $\crk = 3$ and $\ncrk = 4$ in~\cite[Section~3]{Tom26e}. The cases $k_Q = k_R' = 1$ with $a = 4$ follow from~\cite[Proposition~3.1]{Tom26e} by exhibiting two linearly independent kernel vectors in a $5 \times 5$ residual submatrix, which drops its rank to at most $3$. In the final case $k_Q = k_R' = 1$ and $a = 5$, expanding $(W R) P^2 Q \equiv 0$ after applying~\cite[Proposition~3.1]{Tom26e} cancels all cross terms and gives $R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} \widetilde{P}_{2a, 1} Q_{12} \equiv 0$, forcing either $\crk(\mathcal{H}') \le 3$ or $\crk(\mathcal{H}) \le 3$ on the two residual submatrices.

\emph{Organization.}
Section~\ref{sec:m11} proves Theorem~\ref{thm:rank5-m11}. Section~\ref{sec:doubling} proves Lemma~\ref{lem:universal-comp} and Theorem~\ref{thm:doubling-drop}, and displays the resulting small-rank bounds in Table~\ref{tab:small-m}. Section~\ref{sec:border-m4} proves Theorem~\ref{thm:border-dichotomy} and Theorem~\ref{thm:m4-11}, and ends with open questions. All proofs are purely algebraic and do not rely on computation; an ancillary Python script accompanying the archival package independently checks the compression enumerations, the $H_{17}^*$ recursion, the integer determinants of the $12 \times 12$ counterexample, and the finite-field identities.

\section{A Rank-\texorpdfstring{$5$}{5} Span Dichotomy and the Value of \texorpdfstring{$M(11)$}{M(11)}}\label{sec:m11}

Throughout the paper, whenever a linear matrix space $L \subseteq \Mat_{c \times b}(\overline{F})$ of commutative rank $r$ is decomposed around a rank-$r$ element $A = \diag(I_r, 0)$ into $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$, an \emph{admissible} basis change on $\overline{F}^c \times \overline{F}^b$ means a conjugation on $\{1, \dots, r\}$ together with independent row operations on $\{r + 1, \dots, c\}$ and column operations on $\{r + 1, \dots, b\}$. Every admissible basis change preserves $A = \diag(I_r, 0)$ and the identities $R P^k Q \equiv 0$ ($k \ge 0$) of~\cite[Lemma~3.1(1)]{Tom26c}. Notice also that $M(m) \ge M(m - 1) + 1$ for every $m \ge 1$ by taking a direct sum with $E_{1, 1}$ in an independent variable.

\begin{proof}[Proof of Theorem~\ref{thm:rank5-m11}(1)]
We first show that if $(0, 7)$ is the unique minimal compression of $Q$ (that is, $Q$ has no $(p, q)$-compression of size $7$ with $p \ge 1$), then $d^{\mathrm{col}}(Q) \le 9$. Suppose for contradiction that $d_Q := d^{\mathrm{col}}(Q) \ge 10$ and $(0, 7)$ is the unique minimal compression of $Q$. Applying basis changes on $\overline{F}^c$ and $\overline{F}^b$ to expose the $c - d_Q$ zero rows and $b - 7$ zero columns and deleting them gives a subspace $Q_0 \subseteq \Mat_{d_Q \times 7}(\overline{F})$ with $\crk(Q_0) = 5$, $\ncrk(Q_0) = 7$, $d^{\mathrm{col}}(Q_0) = d_Q \ge 10$, and no compression of size at most $7$ with $p \ge 1$.

Pick $A' \in Q_0$ of rank $5$, put $A' = \diag(I_5, 0)$, and write each $X \in Q_0$ in block form $X = \bigl(\begin{smallmatrix} P_Q & Q_Q \\ R_Q & 0 \end{smallmatrix}\bigr)$, where $Q_Q$ has size $5 \times 2$, $R_Q$ has size $(d_Q - 5) \times 5$ (with $d_Q - 5 \ge 5$), $R_Q Q_Q \equiv 0$, and $R_Q P_Q Q_Q \equiv 0$~\cite[Lemma~3.1(1)]{Tom26c}. Because $d^{\mathrm{col}}(Q_0) = d_Q$, the block $R_Q$ satisfies $d^{\mathrm{col}}(R_Q) = d_Q - 5 \ge 5$ (any constant left-kernel vector of $R_Q$ annihilates rows $\{6, \dots, d_Q\}$ of $Q_0$). By~\cite[Lemma~3.1(2)]{Tom26c}, $7 = \ncrk(Q_0) \le 5 + \min(\ncrk(Q_Q), \ncrk(R_Q))$, so $\ncrk(Q_Q) \ge 2$ (hence $\crk(Q_Q) = 2$) and $\ncrk(R_Q) \ge 2$ (hence $\crk(R_Q) \ge 2$). From $R_Q Q_Q \equiv 0$ in $\overline{F}^5$, $\crk(R_Q) \le 5 - 2 = 3$, so $\crk(R_Q) \in \{2, 3\}$.

\emph{Case $\crk(R_Q) = 2$.} By~\cite[Theorem~1.2(1)]{Tom26c}, $2 \le \ncrk(R_Q) \le M(2) = 3$. If $\ncrk(R_Q) = 2$, a minimal $(p_R, q_R)$-compression of $R_Q$ together with rows $\{1, \dots, 5\}$ gives a $(5 + p_R, q_R)$-compression of $Q_0$ of size $7$ with $5 + p_R \ge 5 \ge 1$, contradicting the uniqueness of $(0, 7)$. If $\ncrk(R_Q) = 3$, then $R_Q$ is equivalent to $\Alt_3$~\cite[Section~3]{Tom26c}, so $d^{\mathrm{col}}(R_Q) = 3 < 5 \le d_Q - 5$, a contradiction.

\emph{Case $\crk(R_Q) = 3$.} Here $3 \le \ncrk(R_Q) \le M(3) = 4$. Let $(p_R, q_R)$ be a minimal compression of $R_Q$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase $q_R = 0$.} Then $d^{\mathrm{col}}(R_Q) \le p_R \le 4 < 5 \le d_Q - 5$, a contradiction.
  \item \emph{Subcase $(p_R, q_R) = (0, 3)$.} Here $R_Q = (R_{Q, 1} \mid 0)$ ($(d_Q - 5) \times 3$, generically injective), so $R_Q Q_Q \equiv 0$ forces $Q_{Q, 1} \equiv 0$, $Q_{Q, 2}$ generically invertible $2 \times 2$, and $R_Q P_Q Q_Q \equiv 0$ forces $P_{Q, 12} \equiv 0$. Rows $\{4, 5\}$ and columns $\{1, 2, 3\}$ then form a $(2, 3)$-compression of $Q_0$ of size $5 < 7$, a contradiction.
  \item \emph{Subcase $(p_R, q_R) = (0, 4)$.} Here $R_Q = (R_{Q, 1} \mid 0)$ ($(d_Q - 5) \times 4$, $\crk(R_{Q, 1}) = 3$). Then $\ker(R_{Q, 1})$ is $1$-dimensional over the function field $\overline{F}(Q_0)$, generated by a primitive homogeneous polynomial vector $k_0 \in \overline{F}[Q_0]_{d_0}^4$ (the $\gcd$-reduced vector of signed $3 \times 3$ minors of $3$ independent rows of $R_{Q, 1}$). Write $Q_Q = \binom{Q_{Q, 1}}{q_5}$ ($4 \times 2$ and $1 \times 2$). Because $\crk(Q_Q) = 2$ and $q_5$ has $1$ row, $Q_{Q, 1} \not\equiv 0$; picking a nonzero column of $Q_{Q, 1}$ inside $\ker(R_{Q, 1})$ forces $d_0 \in \{0, 1\}$. If $d_0 = 0$, then $k_0 \in \overline{F}^4 \setminus \{0\}$ is constant, so conjugating $\{1, \dots, 4\}$ zeroes column $4$ of $R_{Q, 1}$, contradicting minimality of $(0, 4)$. Thus $d_0 = 1$, and every vector in $\overline{F}[Q_0]_1^4 \cap \ker(R_{Q, 1})$ is an $\overline{F}$-scalar multiple of $k_0$. Column operations on $\{6, 7\}$ put column $6$ of $Q_{Q, 1}$ into $k_0$ and column $7$ of $Q_{Q, 1}$ into $0$, with $q_{5, 7} \not\equiv 0$. Column $7$ of $R_Q P_Q Q_Q \equiv 0$ gives $R_{Q, 1} p_{15} q_{5, 7} \equiv 0$, hence $R_{Q, 1} p_{15} \equiv 0$, where $p_{15}$ denotes rows $\{1, \dots, 4\}$ of column $5$ of $P_Q$; thus $p_{15} = \gamma k_0$ ($\gamma \in \overline{F}$). Subtracting $\gamma$ times column $6$ from column $5$ zeroes $p_{15}$ without altering rows $\{6, \dots, d_Q\}$; columns $\{1, 2, 3, 4, 6\}$ and row $5$ then form a $(1, 5)$-compression of size $6 < 7$, a contradiction.
  \item \emph{Subcase $(p_R, q_R) = (1, 3)$.} Here $R_Q = \bigl(\begin{smallmatrix} r_1 & r_2 \\ R_{21} & 0 \end{smallmatrix}\bigr)$ with $\ncrk(R_{21}) = 3$. If $\crk(R_{21}) = 2$, then $R_{21}$ is equivalent to $\Alt_3$ and has $d^{\mathrm{col}}(R_{21}) = 3$, so $d^{\mathrm{col}}(R_Q) \le 1 + 3 = 4 < 5 \le d_Q - 5$, a contradiction. If $\crk(R_{21}) = 3$, then $R_{21}$ is generically injective on $3$ columns, forcing $Q_{Q, 1} \equiv 0$, $Q_{Q, 2}$ generically invertible $2 \times 2$, $P_{Q, 12} \equiv 0$, and $r_2 \equiv 0$, giving a $(2, 3)$-compression of size $5 < 7$, a contradiction.
  \item \emph{Subcase $p_R \in \{1, 2\},\; q_R = 2$.} Write $R_Q = \bigl(\begin{smallmatrix} R_{11} & R_{12} \\ R_{21} & 0 \end{smallmatrix}\bigr)$ where $R_{21}$ has $2$ columns and $d_Q - 5 - p_R \ge 3$ rows. By minimality of $(p_R, 2)$, $\ncrk(R_{21}) = 2$, so $\crk(R_{21}) = 2$ (as $M(1) = 1 < 2$), hence $R_{21}$ is generically injective. Thus $Q_{Q, 1} \equiv 0$, $Q_{Q, 2}$ ($3 \times 2$) has rank $2$, and $\binom{P_{Q, 12}}{R_{12}} Q_{Q, 2} \equiv 0$. Letting $\mathbf{m}_0 \in \overline{F}[Q_0]_{d_0}^3$ ($d_0 \in \{0, 1, 2\}$) be the primitive signed-$2 \times 2$-minors vector of $Q_{Q, 2}$ yields a compression of $Q_0$ of size $5$ ($d_0 = 2$) or $6$ ($d_0 \in \{0, 1\}$), as in~\cite[Lemma~3.4, case~(3)]{Tom26c} and~\cite[Section~4]{Tom26d}, contradicting $\ncrk(Q_0) = 7$.
  \item \emph{Subcase $p_R \in \{2, 3\},\; q_R = 1$.} Write $R_Q = \bigl(\begin{smallmatrix} R_{11} & R_{12} \\ \mathbf{r}_{\mathrm{col}} & 0 \end{smallmatrix}\bigr)$, where $\mathbf{r}_{\mathrm{col}} \not\equiv 0$ lies in column $1$ on rows $\{6 + p_R, \dots, d_Q\}$. Row $1$ of $Q_Q$ vanishes; let $Q_{Q, 2}$ be rows $\{2, 3, 4, 5\}$ of $Q_Q$ ($4 \times 2$, rank $2$). The $(1 + p_R) \times 4$ matrix $M := \binom{P_{Q, 12}}{R_{12}}$ (rows $\{1, 6, \dots, 5 + p_R\}$, columns $\{2, 3, 4, 5\}$) satisfies $M Q_{Q, 2} \equiv 0$, so $\crk(M) \le 2$. If $\ncrk(M) \le 2$, applying a minimal compression of $M$ (preserving zero columns $\{6, 7\}$ and zero rows $\{6 + p_R, \dots, d_Q\}$) together with rows $\{2, 3, 4, 5\}$ and column $1$ yields a compression of $Q_0$ of size at most $7$ with $p \ge 4 \ge 1$, contradicting the uniqueness of $(0, 7)$. If $\ncrk(M) = 3$, then $M$ is equivalent to $\Alt_3(k) := \Alt_3(u, s, t)$ in a $3 \times 3$ block (where $k := (s, t, -u)^T$). Conjugating $\{2, 3, 4, 5\}$ zeroes column $5$ of $M$ ($p_{1, 5} \equiv 0$ and column $5$ of $R_{12}$ vanishes), column operations on $\{6, 7\}$ put column $6$ into $(0, k^T, q_{5, 6})^T$ and column $7$ into $(0, 0, 0, 0, q_{5, 7})^T$ with $q_{5, 7} \not\equiv 0$, and rows $\{6, \dots, 5 + p_R\}$, column $7$ of $R_Q P_Q Q_Q \equiv 0$ give $R_{12, \{2, 3, 4\}} P_{\{2, 3, 4\}, 5} \equiv 0$. Since $P_{Q, 12}$ contributes only $1$ row to the $3$-dimensional row space of $M$, $R_{12, \{2, 3, 4\}}$ contains two linearly independent rows $w_1^T \Alt_3(k)$ and $w_2^T \Alt_3(k)$. Extending $(w_1, w_2)$ to $W \in \GL_3(\overline{F})$ and using $w_i^T \Alt_3(k) W = (\det W)\, e_i^T \Alt_3(W^{-1} k)$ over $\overline{F}[Q_0]$ (as in~\cite[Section~4]{Tom26d}) yields $P_{\{2, 3, 4\}, 5} = \gamma k$ ($\gamma \in \overline{F}$). Subtracting $\gamma$ times column $6$ from column $5$ zeroes $P_{\{2, 3, 4\}, 5}$ while preserving $p_{1, 5} = 0$ and column $5$ of $R_Q = 0$; columns $\{1, 2, 3, 4, 6\}$ and row $5$ form a $(1, 5)$-compression of size $6 < 7$, a contradiction.
\end{itemize}
Thus $d^{\mathrm{col}}(Q) \le 9$ whenever $(0, 7)$ is the unique minimal compression of $Q$.

Now let $Q \subseteq \Mat_{c \times b}(\overline{F})$ be arbitrary with $\crk(Q) = 5$ and $\ncrk(Q) = 7$. If $(0, 7)$ is its unique minimal compression, then~(i) holds. Otherwise let $(p, q)$ be a minimal compression of $Q$ with $p \ge 1$ ($p + q = 7$), writing $Q = \bigl(\begin{smallmatrix} Q_{11} & Q_{12} \\ Q_{21} & 0 \end{smallmatrix}\bigr)$, where $\ncrk(Q_{12}) = p$, $\ncrk(Q_{21}) = q$, and $\crk(Q_{12}) + \crk(Q_{21}) \le 5$:
\begin{itemize}[leftmargin=2em]
  \item $(p, q) = (7, 0)$: $d^{\mathrm{col}}(Q) \le 7 \le 9$, so~(i) holds.
  \item $(p, q) = (6, 1)$: (ii) holds.
  \item $(p, q) = (5, 2)$ or $(2, 5)$: since $M(3) = 4 < 5$ and $M(1) = 1 < 2$, $\crk(Q_{12}) + \crk(Q_{21}) \ge 4 + 2 = 6 > 5$, impossible.
  \item $(p, q) = (4, 3)$: $\crk(Q_{12}) \ge 3$ and $\crk(Q_{21}) \ge 2$ force $\crk(Q_{21}) = 2$ and $\ncrk(Q_{21}) = 3$, so $Q_{21}$ is equivalent to $\Alt_3$ and $d^{\mathrm{col}}(Q) \le 4 + 3 = 7 \le 9$, giving~(i).
  \item $(p, q) = (3, 4)$: (iii) holds.
  \item $(p, q) = (1, 6)$: $\crk(Q_{12}) = 1$ and $\ncrk(Q_{21}) = 6 > M(3)$ force $\crk(Q_{21}) = 4$ and $\ncrk(Q_{21}) = 6$; by rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d}, $d^{\mathrm{col}}(Q_{21}) = 6$, so $d^{\mathrm{col}}(Q) \le 1 + 6 = 7 \le 9$, giving~(i).
\end{itemize}
The statement for $R$ follows by transposing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank5-m11}(2)]
The direct sum $X(2, 5) \oplus \Alt_3 \oplus \Alt_3 \oplus E_{1, 1}$ in independent variables~\cite[Theorem~1.1(1)--(3)]{Tom26c} has $\crk = 6 + 2 + 2 + 1 = 11$ and $\ncrk = 10 + 3 + 3 + 1 = 17$, giving $M(11) \ge 17$.

For the upper bound, pass to $L_{\overline{F}}$ via~\cite[Lemma~2.1]{Tom26c}, and suppose for contradiction that $\crk(L_{\overline{F}}) = 11$ and $\ncrk(L_{\overline{F}}) \ge 18$, so $b, c \ge 18 > 11$ and $N := \ncrk(L_{\overline{F}}) - 11 \ge 7$. Decompose $L_{\overline{F}}$ around $A = \diag(I_{11}, 0)$ into $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, with $r_Q := \crk(Q)$ and $r_R := \crk(R)$. Then $r_Q + r_R \le 11$ and $\ncrk(Q), \ncrk(R) \ge N \ge 7$. Since $M(4) = 6 < 7$, we have $r_Q, r_R \ge 5$. Up to transposing $L_{\overline{F}}$, $(r_Q, r_R) \in \{(5, 5), (5, 6)\}$; since $M(5) = 7$, we obtain $N = 7$ and $\ncrk(Q) = 7$.

For any $(p_Q, q_Q)$-compression of $Q$, the residual submatrix $\mathcal{M}$ of~\cite[Lemma~2.1]{Tom26e} satisfies $7 = N \le \ncrk(\mathcal{M}) \le M(\crk(\mathcal{M}))$ and
\[
  \crk(\mathcal{M}) \le 11 - r_R + \crk(R_1) - \crk(Q_{12}) \le 11 - r_R - 2 r_Q + p_Q + 2 q_Q.
\]
Because $M(0), \dots, M(4) \le 6 < 7$, every compression $(p_Q, q_Q)$ of $Q$ must satisfy $\crk(\mathcal{M}) \ge 5$. We draw three consequences:
\begin{itemize}[leftmargin=2em]
  \item At $(p_Q, q_Q) = (d_Q, 0)$, $5 \le 11 - r_R - 10 + d_Q$, i.e., $d_Q \ge r_R + 4$.
  \item At any $(6, 1)$-compression of $Q$, $5 \le 11 - r_R - 10 + 6 + 2 = 9 - r_R \le 4$, impossible. Thus $Q$ admits no $(6, 1)$-compression.
  \item At any $(3, 4)$-compression of $Q$, since $M(1) = 1 < 3$ and $M(2) = 3 < 4$, minimality forces $\crk(Q_{12}) = 2$ (so $Q_{12}$ is equivalent to $\Alt_3$ on $3$ rows $S_1$), $\crk(Q_{21}) = 3$, and $\ncrk(Q_{21}) = 4$. From $R_1 Q_{12} \equiv 0$ in $\overline{F}^3$, $\crk(R_1) \le 3 - 2 = 1$, so $5 \le \crk(\mathcal{M}) \le 11 - r_R + \crk(R_1) - 2 = 9 - r_R + \crk(R_1)$.
\end{itemize}

\emph{Pair $(r_Q, r_R) = (5, 6)$.} Here $d_Q \ge 6 + 4 = 10$, and the $(3, 4)$ inequality gives $5 \le 3 + \crk(R_1) \le 4$, impossible. Thus $Q$ has $d_Q \ge 10$ and admits neither a $(6, 1)$-compression nor a $(3, 4)$-compression, contradicting Theorem~\ref{thm:rank5-m11}(1).

\emph{Pair $(r_Q, r_R) = (5, 5)$.} Here $\ncrk(Q) = \ncrk(R) = 7$, $d_Q \ge 9$, $d_R \ge 9$, and neither $Q$ nor $R^T$ admits a $(6, 1)$-compression.

\emph{Subcase A: $Q$ admits a $(3, 4)$-compression (or symmetrically $R$ admits a $(4, 3)$-compression).} Assume $Q$ has a $(3, 4)$-compression ($Q_{12}$ equivalent to $\Alt_3$ on $3$ rows $S_1$; $Q_{21}$ on $8$ rows $S_2$ and $4$ columns with $\crk(Q_{21}) = 3$ and $\ncrk(Q_{21}) = 4$). The residual bound $5 \le 4 + \crk(R_1)$ forces $\crk(R_1) = 1$, and by~\cite[Lemma~3.2]{Tom26c} row operations on $R$ confine $R_1$ to row $1$, leaving rows $\{2, \dots, c - 11\}$ equal to $(0 \mid R_{22})$ on $S_2$ ($8$ columns) with $\crk(R_{22}) \le 5 - 1 = 4$ and $\ncrk(R_{22}) \ge 7 - 1 = 6$. Hence $\crk(R_{22}) = 4$ and $\ncrk(R_{22}) = 6$, and rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d} forces $d^{\mathrm{row}}(R_{22}) = 6$: $R_{22}$ lives on a $6$-dimensional subspace $W_6 \subseteq S_2$ and vanishes on the $2$ complementary coordinates $\{10, 11\}$.

Restricting $Q_{21}$ to $W_6$ gives $R_{22} Q_{21}|_{W_6} \equiv 0$ in $W_6 \cong \overline{F}^6$, so $\crk(Q_{21}|_{W_6}) \le 6 - 4 = 2$, while $4 = \ncrk(Q_{21}) \le 2 + \ncrk(Q_{21}|_{W_6})$ gives $\ncrk(Q_{21}|_{W_6}) \in \{2, 3\}$. If $\ncrk(Q_{21}|_{W_6}) = 3$, then $Q_{21}|_{W_6}$ is equivalent to $\Alt_3$ on $3$ coordinates of $W_6$, and~\cite[Lemma~3.2]{Tom26c} gives $\ncrk(R_{22}) \le 1 + 3 = 4 < 6$, a contradiction. If $\ncrk(Q_{21}|_{W_6}) = 2$, let $(p', q')$ be a minimal compression of $Q_{21}|_{W_6}$ ($p' + q' = 2$):
\begin{itemize}[leftmargin=2em]
  \item $(p', q') = (2, 0)$ gives $d_Q \le 3 + 2 + 2 = 7 < 9$, a contradiction.
  \item $(p', q') = (1, 1)$ puts columns $\{2, 3, 4\}$ of $Q_{21}|_{W_6}$ purely in row $1$ of $W_6$, and at least one of those columns is nonzero (otherwise $(0, 1)$ compresses $Q_{21}|_{W_6}$); then $R_{22} Q_{21}|_{W_6} \equiv 0$ zeroes column $1$ of $R_{22}$, contradicting $d^{\mathrm{row}}(R_{22}) = 6$.
  \item $(p', q') = (0, 2)$ confines $Q_{21}|_{W_6}$ to $2$ columns of $Q_{21}$; covering $Q$ by the $5$ rows $S_1 \sqcup \{10, 11\}$ and those $2$ columns yields a $(5, 2)$-compression of $Q$ of size $7$, contradicting the exclusion of $(5, 2)$ in the proof of Theorem~\ref{thm:rank5-m11}(1).
\end{itemize}

\emph{Subcase B: Neither $Q$ nor $R^T$ admits a $(3, 4)$-compression.} Since $(7, 0)$, $(4, 3)$, and $(1, 6)$ all give $d \le 7 < 9$, $(5, 2)$ and $(2, 5)$ are impossible, and $(6, 1)$ is ruled out above, $(0, 7)$ is the unique minimal compression of $Q$ and $(7, 0)$ is the unique minimal compression of $R$. By Theorem~\ref{thm:rank5-m11}(1), $d_Q \le 9$ and $d_R \le 9$; combined with $d_Q, d_R \ge 9$, this forces $d_Q = d_R = 9$.

Delete the $11 - d_Q = 2$ columns of $R$ outside $V_Q := \mathrm{span}\{\im Q\}$ ($\dim V_Q = 9$) to obtain $\overline{R}$ on $V_Q$ with $\overline{R} Q \equiv 0$ inside $V_Q \cong \overline{F}^9$. Then $\crk(\overline{R}) \le 9 - 5 = 4$ and $7 = \ncrk(R) \le 2 + \ncrk(\overline{R})$, so $\ncrk(\overline{R}) \in \{5, 6\}$. If $\ncrk(\overline{R}) = 6$, then $\crk(\overline{R}) = 4$ and rank-$4$ rigidity gives $d^{\mathrm{row}}(\overline{R}) = 6$ on $W_6 \subseteq V_Q$ (vanishing on $3$ coordinates of $V_Q$); deleting those $3$ rows of $Q$ leaves $Q|_{W_6}$ with $\crk(Q|_{W_6}) \le 6 - 4 = 2$ and $\ncrk(Q|_{W_6}) \ge 7 - 3 = 4 > M(2) = 3$, a contradiction. Therefore $\ncrk(\overline{R}) = 5$. Let $(p, q)$ be a minimal compression of $\overline{R}$ ($p + q = 5$). Covering $R$ by the $p$ rows of $\overline{R}$, the $q$ columns of $\overline{R}$ inside $V_Q$, and the $2$ columns of $R$ outside $V_Q$ produces a $(p, q + 2)$-compression of $R$ of size $p + q + 2 = 7$ with $q + 2 \ge 2 \ge 1$, contradicting that $(7, 0)$ is the unique minimal compression of $R$.

Every case yields a contradiction, proving $M(11) = 17$.
\end{proof}

\section{A Compression Inequality, \texorpdfstring{$M(12)$}{M(12)} and \texorpdfstring{$M(13)$}{M(13)}, and the Bound \texorpdfstring{$H_{17}^*(r)$}{H*\_17(r)}}\label{sec:doubling}

By~\cite[Theorem~1.2(1)]{Tom26c},~\cite[Theorem~1.2(2)]{Tom26d}, and Theorem~\ref{thm:rank5-m11}(2), the exact values of $M(r)$ for $0 \le r \le 11$ are $0, 1, 3, 4, 6, 7$, $10, 11, 13, 14, 16, 17$. We now prove Lemma~\ref{lem:universal-comp} and use it to prove Theorem~\ref{thm:doubling-drop}.

\begin{lemma}\label{lem:universal-comp}
Let $L \subseteq \Mat_{c \times b}(\overline{F})$ be a linear matrix space of arbitrary dimension with $r := \crk(L) \ge 1$, $b, c > r$, and $N := \ncrk(L) - r \ge 1$. Decompose $L$ around a rank-$r$ element $A = \diag(I_r, 0) \in L$ as $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$, with $r_Q := \crk(Q)$ and $r_R := \crk(R)$, and let $r_{\min} := \min\{m \ge 0 : M(m) \ge N\}$ (so every matrix space with $\ncrk \ge N$ has $\crk \ge r_{\min}$; in particular $r_Q, r_R \ge r_{\min}$). Set $\Delta_Q := (r - r_R) - r_{\min}$ (so $\Delta_Q \ge r_Q - r_{\min} \ge 0$).
\begin{enumerate}[label=(\arabic*)]
  \item Every $(p, q)$-compression of $Q(L)$ (minimal or not), written in admissible bases as $Q = \bigl(\begin{smallmatrix} Q_{11} & Q_{12} \\ Q_{21} & 0 \end{smallmatrix}\bigr)$ ($p$ and $r - p$ rows; $q$ and $b - r - q$ columns), satisfies
  \[
    p \ge 2\crk(Q_{12}) - \Delta_Q \qquad \text{and} \qquad p + 2 q \ge 2 r_Q - \Delta_Q.
  \]
  In particular, if $\Delta_Q = 0$, then every minimal $(p, q)$-compression of $Q(L)$ has $p = 0$.
  \item Suppose $Q$ has a unique minimal compression $(0, q)$ (so $q = \ncrk(Q)$ and no compression of $Q$ of size at most $q$ has $p' > 0$). Drop zero columns so $Q \subseteq \Mat_{r \times q}(\overline{F})$, pick $B_0 \in Q$ of rank $k := r_Q$, and write
  \[
    Q(t, x) = \begin{pmatrix} t I_k + P_Q(x) & Q_Q(x) \\ R_Q(x) & 0 \end{pmatrix}
  \]
  in adapted bases of $\overline{F}^r$ and $\overline{F}^q$, where $Q_Q$ has size $k \times (q - k)$ with $r_{Q_Q} := \crk(Q_Q)$ and $\ncrk(Q_Q) = q - k$, and $R_Q$ has size $(r - k) \times k$ with $r_{R_Q} := \crk(R_Q) \le k - r_{Q_Q}$. Let $(a, b)$ be any minimal compression of $R_Q$ ($a + b = \ncrk(R_Q)$), inducing a $(k + a, b)$-compression of $Q$ with top-right block
  \[
    Q_{12}(t, x) = \begin{pmatrix} t I_{k - b} + P_{uu}(x) & Q_u(x) \\ P_{cu}(x) & Q_c(x) \\ R_{1, u}(x) & 0 \end{pmatrix}
  \]
  and Schur complement $S(t, x) := \binom{Q_c(x)}{0} - \binom{P_{cu}(x)}{R_{1, u}(x)}(t I_{k - b} + P_{uu}(x))^{-1} Q_u(x)$ of rank $\sigma := \rank_{\overline{F}(t, x)} S(t, x)$. Then:
  \begin{enumerate}[label=(\alph*)]
    \item $a + b > q - k$, and $a + 2 b \ge k - \Delta_Q + 2 \sigma \ge k - \Delta_Q + 2\crk(Q_c)$;
    \item if $\sigma = 0$ and $k - b > 0$, then $Q$ admits a compression of size at most $k + M(k - b - r_{Q_Q})$ with $p' \ge k - b > 0$, hence $k + M(k - b - r_{Q_Q}) > q$;
    \item if $\sigma = 1$ and $k - b > 0$, then $Q$ admits a compression of size at most $k + M(k - b - r_{Q_Q} + 1 + \crk(Q_c))$ with $p' \ge k - b > 0$, hence $k + M(k - b - r_{Q_Q} + 1 + \crk(Q_c)) > q$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathcal{M} = \bigl(\begin{smallmatrix} P_{21} & Q_{21} \\ R_1 & 0 \end{smallmatrix}\bigr)$ be the residual matrix of~\cite[Lemma~2.1]{Tom26e}. Since $\ncrk(\mathcal{M}) \ge N$, we have $\crk(\mathcal{M}) \ge r_{\min}$. At a generic point $B_0' \in L$ where $\mathcal{M}, R, R_1, Q_{12}$ simultaneously attain their commutative ranks, the proof of~\cite[Lemma~2.1]{Tom26d} and~\cite[Lemma~2.2(3)]{Tom26e} gives
\[
  r_{\min} \le \crk(\mathcal{M}) \le (r - r_R) + \crk(R_1) - \crk(Q_{12}).
\]
Because $R Q \equiv 0$ on the right $b - r - q$ columns of $Q$ (where the bottom $r - p$ rows of $Q$ vanish), we have $R_1(B_0') Q_{12}(B_0') = 0$ inside $\overline{F}^p$, so $\crk(R_1) = \rank R_1(B_0') \le p - \rank Q_{12}(B_0') = p - \crk(Q_{12})$. Substituting gives $r_{\min} \le (r - r_R) + p - 2\crk(Q_{12})$, i.e., $p \ge 2\crk(Q_{12}) - \Delta_Q$. The second inequality comes from $r_{\min} \le \crk(\mathcal{M}) \le r - r_R - 2 r_Q + p + 2 q$~\cite[Lemma~2.1]{Tom26e}.

If $\Delta_Q = 0$ and $(p, q)$ is a minimal compression of $Q$, then $\ncrk(Q_{12}) = p$ (any smaller $(u, v)$-compression of $Q_{12}$ with $u + v < p$ yields a $(u, q + v)$-compression of $Q$ of size $u + q + v < p + q$). If $\crk(Q_{12}) \ge 1$, then $p = \ncrk(Q_{12}) \le 2\crk(Q_{12}) - 1 < 2\crk(Q_{12})$, contradicting $p \ge 2\crk(Q_{12})$. Hence $\crk(Q_{12}) = 0$, so $Q_{12} \equiv 0$ and $p = \ncrk(Q_{12}) = 0$.

(2) In the block form of $Q(t, x)$, covering the top $k$ rows gives $q = \ncrk(Q) \le k + \ncrk(Q_Q) \le k + (q - k) = q$, so $\ncrk(Q_Q) = q - k$; from $R_Q Q_Q \equiv 0$ inside $\overline{F}^k$, $r_{R_Q} \le k - r_{Q_Q}$. Split $\{1, \dots, k\} = C_{\mathrm{unc}} \sqcup C_{\mathrm{cov}}$ ($k - b$ and $b$ coordinates) and $\{k + 1, \dots, r\} = R_{\mathrm{cov}} \sqcup R_{\mathrm{unc}}$ ($a$ and $r - k - a$ rows) for the minimal $(a, b)$-compression of $R_Q$, so $R_Q$ vanishes on $R_{\mathrm{unc}} \times C_{\mathrm{unc}}$. Covering rows $\{1, \dots, k\} \sqcup R_{\mathrm{cov}}$ ($k + a$ rows) and columns $C_{\mathrm{cov}}$ ($b$ columns) gives a $(k + a, b)$-compression of $Q$ of size $k + a + b$ with $p = k + a \ge k > 0$ (using admissible basis changes on $\overline{F}^r$ and column operations on $\overline{F}^q$). By uniqueness of $(0, q)$, $k + a + b > q$, i.e., $a + b > q - k$.

Because $\det(t I_{k - b} + P_{uu}(x))$ is monic of degree $k - b$ in $t$, $\crk(Q_{12}) = (k - b) + \sigma$. Expanding
\[
  S(t, x) = \begin{pmatrix} Q_c(x) \\ 0 \end{pmatrix} - t^{-1} \begin{pmatrix} P_{cu}(x) Q_u(x) \\ R_{1, u}(x) Q_u(x) \end{pmatrix} + O(t^{-2})
\]
in $\overline{F}(x)((t^{-1}))$, any nonzero $m \times m$ minor of $Q_c(x)$ appears as the $t^0$-coefficient of the corresponding $m \times m$ minor of $S(t, x)$, so $\sigma \ge \crk(Q_c)$. Part~(1) at $p = k + a$ gives $k + a \ge 2(k - b + \sigma) - \Delta_Q$, i.e., $a + 2 b \ge k - \Delta_Q + 2 \sigma$, proving~(a).

For~(b): if $\sigma = 0$, then $S(t, x) \equiv 0$, so its $t^0$- and $t^{-1}$-coefficients give $Q_c \equiv 0$ and $\binom{P_{cu}}{R_{1, u}} Q_u \equiv 0$. Since $Q_c \equiv 0$, $\crk(Q_u) = \crk(Q_Q) = r_{Q_Q}$ inside $\overline{F}^{k - b}$, so $\crk\binom{P_{cu}}{R_{1, u}} \le (k - b) - r_{Q_Q}$ and $\ncrk\binom{P_{cu}}{R_{1, u}} \le M(k - b - r_{Q_Q})$. Covering rows $C_{\mathrm{unc}}$ ($k - b$ rows), columns $C_{\mathrm{cov}}$ ($b$ columns), and a minimal $(u, v)$-compression of $\binom{P_{cu}}{R_{1, u}}$ covers all of $Q$ (since $Q_c \equiv 0$ and $R_Q$ vanishes on $R_{\mathrm{unc}} \times C_{\mathrm{unc}}$) with $p' = (k - b) + u \ge k - b > 0$ and size at most $(k - b) + b + M(k - b - r_{Q_Q}) = k + M(k - b - r_{Q_Q})$, which must exceed $q$ by uniqueness of $(0, q)$.

For~(c): if $\sigma = 1$ and $\crk(Q_c) = 0$, then $Q_c \equiv 0$, $\crk(Q_u) = r_{Q_Q}$, and every $2 \times 2$ minor of $S(t, x)$ vanishes; extracting its leading $t^{-2}$-coefficient shows that $\rank_{\overline{F}(x)}\bigl(\binom{P_{cu}}{R_{1, u}} Q_u\bigr) \le 1$. By Sylvester's rank inequality, $\crk\binom{P_{cu}}{R_{1, u}} \le 1 + (k - b - r_{Q_Q})$, so the same covering gives size at most $k + M(k - b - r_{Q_Q} + 1)$ with $p' \ge k - b > 0$.

Now suppose $\sigma = 1$ and $\crk(Q_c) = 1$. Since $M(1) = 1$, $\ncrk(Q_c) = 1$, so $Q_c \subseteq \Mat_{b \times (q - k)}(\overline{F})$ is either $(0, 1)$-compressible or $(1, 0)$-compressible.
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase $(0, 1)$-compressible:} Constant column operations on $\{k + 1, \dots, q\}$ put $Q_c = (\mathbf{q}_c \mid 0)$ (first column $\mathbf{q}_c \not\equiv 0$, remaining $q - k - 1$ columns zero); write $Q_u = (q_{u, 1} \mid Q_{u, \mathrm{rest}})$. Since $\crk(Q_Q) = r_{Q_Q}$ and $Q_c$ has only one nonzero column, $d := \crk(Q_{u, \mathrm{rest}}) \ge r_{Q_Q} - 1$. In $S(t, x)$, column $1$ is $\binom{\mathbf{q}_c(x)}{0} + O(t^{-1})$ while the remaining columns are $-t^{-1} \binom{P_{cu}(x)}{R_{1, u}(x)} Q_{u, \mathrm{rest}}(x) + O(t^{-2})$. Since $\rank_{\overline{F}(t, x)} S(t, x) = 1$, every $2 \times 2$ minor pairing column $1$ with a remaining column vanishes; extracting its $t^{-1}$-coefficient shows that every column of $\binom{P_{cu}}{R_{1, u}} Q_{u, \mathrm{rest}}$ lies in $\overline{F}(x) \cdot \binom{\mathbf{q}_c}{0}$. Picking $d$ linearly independent columns $v_1, \dots, v_d \in \overline{F}(x)^{k - b}$ of $Q_{u, \mathrm{rest}}$ with $\binom{P_{cu}}{R_{1, u}} v_j = \lambda_j \binom{\mathbf{q}_c}{0}$ ($\lambda_j \in \overline{F}(x)$), the $(a + b) \times (k - b + 1)$ block
  \[
    \widehat{B} := \begin{pmatrix} P_{cu} & \mathbf{q}_c \\ R_{1, u} & 0 \end{pmatrix}
  \]
  annihilates the $d$ linearly independent vectors $\binom{v_j}{-\lambda_j} \in \overline{F}(x)^{k - b + 1}$, so $\crk(\widehat{B}) \le (k - b + 1) - d \le k - b - r_{Q_Q} + 2$ and $\ncrk(\widehat{B}) \le M(k - b - r_{Q_Q} + 2)$. Covering rows $C_{\mathrm{unc}}$ ($k - b$ rows), columns $C_{\mathrm{cov}}$ ($b$ columns), and a minimal $(u, v)$-compression of $\widehat{B}$ covers all of $Q$ (since columns $\{k + 2, \dots, q\}$ vanish outside $C_{\mathrm{unc}}$ and $R_Q$ vanishes on $R_{\mathrm{unc}} \times C_{\mathrm{unc}}$) with $p' = (k - b) + u \ge k - b > 0$ and size at most $k + M(k - b - r_{Q_Q} + 2)$, which must exceed $q$.
  \item \emph{Subcase $(1, 0)$-compressible:} Conjugate the $b$ coordinates of $C_{\mathrm{cov}}$ by $G \in \GL_b(\overline{F})$ (acting by $G$ on rows $C_{\mathrm{cov}}$ and $G^{-1}$ on columns $C_{\mathrm{cov}}$; this preserves $t I_b$, leaves $C_{\mathrm{unc}}$, $Q_u$, $R_{1, u}$, and the $R_{\mathrm{unc}} \times C_{\mathrm{unc}}$ zero block untouched, and left-multiplies $S(t, x)$ by $\diag(G, I_a)$, preserving $\sigma = 1$) so that $Q_c = \binom{\mathbf{w}(x)^T}{0_{(b - 1) \times (q - k)}}$ for a nonzero linear row vector $\mathbf{w}(x)^T \in (\overline{F}[x]_1)^{1 \times (q - k)}$. Split the transformed $P_{cu} = \binom{p_{c_1, u}}{P_{c', u}}$ into row $c_1$ ($1$ row) and remaining $b - 1$ rows $C'_{\mathrm{cov}}$, and set $B' := \binom{P_{c', u}}{R_{1, u}}$ of size $(b - 1 + a) \times (k - b)$. In $S(t, x)$, row $1$ is $\mathbf{w}(x)^T + O(t^{-1})$ while rows $\{2, \dots, b + a\}$ are $-t^{-1} B'(x) Q_u(x) + O(t^{-2})$. Since $\rank_{\overline{F}(t, x)} S(t, x) = 1$, every $2 \times 2$ minor pairing row $1$ with any row of $B' Q_u$ vanishes; extracting its $t^{-1}$-coefficient shows that every row of $B' Q_u$ is an $\overline{F}(x)$-scalar multiple of $\mathbf{w}(x)^T$. Setting $K_w := \ker_{\overline{F}(x)}(\mathbf{w}(x)^T) \subseteq \overline{F}(x)^{q - k}$ (codimension $1$), we obtain $B'(Q_u(K_w)) = \{0\}$. Since all rows of $Q_c$ vanish on $K_w$,
  \[
    \dim_{\overline{F}(x)} Q_u(K_w) = \dim_{\overline{F}(x)} Q_Q(K_w) \ge \rank_{\overline{F}(x)}(Q_Q) - 1 = r_{Q_Q} - 1,
  \]
  so $k - b - r_{Q_Q} + 1 \ge 0$ and $\crk(B') \le (k - b) - \dim Q_u(K_w) \le k - b - r_{Q_Q} + 1$. Covering rows $C_{\mathrm{unc}} \sqcup \{c_1\}$ ($k - b + 1$ rows), columns $C_{\mathrm{cov}}$ ($b$ columns), and a minimal $(u, v)$-compression of $B'$ covers all of $Q$ (since columns $\{k + 1, \dots, q\}$ vanish on $C'_{\mathrm{cov}} \sqcup R_{\mathrm{cov}} \sqcup R_{\mathrm{unc}}$ and $R_Q$ vanishes on $R_{\mathrm{unc}} \times C_{\mathrm{unc}}$) with $p' = (k - b + 1) + u \ge k - b + 1 > 0$ and size at most
  \[
    (k - b + 1) + b + M(k - b - r_{Q_Q} + 1) = k + 1 + M(k - b - r_{Q_Q} + 1) \le k + M(k - b - r_{Q_Q} + 2),
  \]
  using $M(m) \ge M(m - 1) + 1$ for every $m \ge 1$. Uniqueness of $(0, q)$ again forces $k + M(k - b - r_{Q_Q} + 2) > q$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:doubling-drop}]
By~\cite[Lemma~2.1]{Tom26c}, we work over $\overline{F}$ for all upper bounds. For the lower bounds of~(1), the exterior space $X(2, 5)$ has $\crk = 6$ and $\ncrk = 10$~\cite[Theorem~1.1(1)--(3)]{Tom26c}, so direct sums in independent variables give $X(2, 5) \oplus X(2, 5)$ with $(\crk, \ncrk) = (12, 20)$ and $X(2, 5) \oplus X(2, 5) \oplus E_{1, 1}$ with $(\crk, \ncrk) = (13, 21)$.

\emph{Part (1): $M(12) \le 20$ and $M(13) \le 21$.}
Suppose for contradiction that $r \in \{12, 13\}$ and $N := \ncrk(L) - r \ge 9$. Since $M(5) = 7 < 9$, we have $r_{\min} \ge 6$. If $N \ge 11$, then $M(6) = 10 < 11$ forces $r_Q, r_R \ge 7$, contradicting $r_Q + r_R \le 13$; hence $N \in \{9, 10\}$ and $r_{\min} = 6$. Since $r_Q, r_R \ge 6$ and $r_Q + r_R \le r \le 13$, up to transposing $L$ we have $r_Q = 6$ and either $(r, r_R) \in \{(12, 6), (13, 7)\}$ ($\Delta_Q = 0$) or $(r, r_R) = (13, 6)$ ($\Delta_Q = 1$).

First we show that $(0, 9)$ is the unique minimal compression of $Q$ and $q := \ncrk(Q) = 9$. Since $9 \le N \le q \le M(6) = 10$, we have $q \in \{9, 10\}$. If $\Delta_Q = 0$, Lemma~\ref{lem:universal-comp}(1) forces $p = 0$ for every minimal compression of $Q$. If $\Delta_Q = 1$ ($r = 13, r_Q = r_R = 6$), any minimal compression $(p, q')$ of $Q$ satisfies $p + q' = q \in \{9, 10\}$, $p = \ncrk(Q_{12}) \le M(c_{12})$, $q' = \ncrk(Q_{21}) \le M(c_{21})$ with $c_{12} + c_{21} \le 6$, and $p \ge 2 c_{12} - 1$ by Lemma~\ref{lem:universal-comp}(1). Checking $c_{12} \in \{0, \dots, 6\}$ using $M(0), \dots, M(6) = 0, 1, 3, 4, 6, 7, 10$:
\begin{itemize}[leftmargin=2em]
  \item $c_{12} = 0$ gives $(0, q)$;
  \item $c_{12} = 1$ gives $p = 1$ and $c_{21} \le 5$, so $p + q' \le 1 + M(5) = 8 < 9$, impossible;
  \item $c_{12} = 2$ gives $p = 3$ and $c_{21} \le 4$, so $p + q' \le 3 + M(4) = 9$, possible only when $q = 9$ and $(p, q') = (3, 6)$ with $\crk(Q_{21}) = 4$ and $\ncrk(Q_{21}) = 6$;
  \item $c_{12} \in \{3, 4, 5, 6\}$ gives $M(c_{12}) < 2 c_{12} - 1$, impossible.
\end{itemize}
At $(p, q') = (3, 6)$, rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d} gives $d^{\mathrm{col}}(Q_{21}) = 6$, so $d_Q \le 3 + 6 = 9$, whereas Lemma~\ref{lem:universal-comp}(1) at $(d_Q, 0)$ gives $d_Q \ge 2(6) - 1 = 11$, a contradiction. Thus $(0, q)$ is the unique minimal compression of $Q$ in both cases $\Delta_Q \in \{0, 1\}$. Applying Lemma~\ref{lem:universal-comp}(2) ($k = 6$), if $q = 10$ then $\ncrk(Q_Q) = 4 > 3 = M(2)$ gives $r_{Q_Q} \ge 3$, so $r_{R_Q} \le 3$ and $a + b = \ncrk(R_Q) \le M(3) = 4 = q - k$, contradicting Lemma~\ref{lem:universal-comp}(2)(a). Hence $q = 9$.

Since $\ncrk(Q_Q) = 3 > 1 = M(1)$, we have $r_{Q_Q} \in \{2, 3\}$.

\emph{Case $r_{Q_Q} = 2$.} By~\cite[Section~3]{Tom26c}, in adapted bases of $\{1, \dots, 6\} = U_3 \sqcup V_3$ and $\{7, 8, 9\}$ we have $Q_Q(x) = \binom{\Alt_3(k(x))}{0}$, where $k = (k_1, k_2, k_3)^T$ are $3$ linearly independent linear forms in $x$. From $R_{Q, U}(x) \Alt_3(k(x)) \equiv 0$, every variable outside $\mathrm{span}(k_1, k_2, k_3)$ annihilates $\Alt_3(k)$ and hence vanishes in $R_{Q, U}$ (since $\mathrm{span}\{\im \Alt_3(k)\} = \overline{F}^3$), and by~\cite[Lemma~3.2]{Tom26c} every row of $R_{Q, U}$ is an $\overline{F}$-scalar multiple of $k(x)^T$. Row operations on $\{7, \dots, r\}$ concentrate $R_{Q, U}$ into at most $1$ row (say row $7$). Form the $(7, 3)$-compression of $Q$ (rows $U_3 \sqcup V_3 \sqcup \{7\}$, columns $V_3$), whose top-right block is
\[
  Q_{12}(t, x) = \begin{pmatrix} t I_3 + P_{UU}(x) & \Alt_3(k(x)) \\ P_{VU}(x) & 0 \\ \lambda k(x)^T & 0 \end{pmatrix} \qquad (\lambda \in \{0, 1\}),
\]
with Schur complement $S(t, x) = -\binom{P_{VU}(x)}{\lambda k(x)^T}(t I_3 + P_{UU}(x))^{-1} \Alt_3(k(x))$. By Lemma~\ref{lem:universal-comp}(1) at $p = 7$ ($\Delta_Q \le 1$), $7 \ge 2(3 + \sigma) - 1$ gives $\sigma \le 1$, so the $t^{-1}$-coefficient $P_{VU}(x) \Alt_3(k(x))$ ($3 \times 3$, homogeneous degree $2$) has rank at most $1$ over $\overline{F}(x)$.
\begin{itemize}[leftmargin=2em]
  \item If $P_{VU}(x) \Alt_3(k(x)) \equiv 0$, then every row of $P_{VU}$ is also an $\overline{F}$-scalar multiple of $k(x)^T$, so row operations on $V_3 \sqcup \{7, \dots, r\}$ concentrate $\binom{P_{VU}}{R_{Q, U}}$ into at most $1$ row; covering the three rows of $U_3$, that one row, and the three columns of $V_3$ gives a $(4, 3)$-compression of $Q$ of size $7 < 9$, a contradiction.
  \item If $\rank_{\overline{F}(x)}(P_{VU}(x) \Alt_3(k(x))) = 1$, choose a primitive homogeneous vector $\mathbf{v} \in \overline{F}[x]_{d_v}^3$ (a $\gcd$-reduced nonzero column of $P_{VU} \Alt_3(k)$) and write $P_{VU}(x) \Alt_3(k(x)) = \mathbf{v}(x) \mathbf{w}(x)^T$ with nonzero homogeneous $\mathbf{w} \in \overline{F}[x]_{2 - d_v}^3$ ($d_v \in \{0, 1, 2\}$):
  \begin{itemize}
    \item $d_v = 2$: $\mathbf{w} \in \overline{F}^3 \setminus \{0\}$ is constant, contradicting $0 \equiv P_{VU}(x)\Alt_3(k(x)) k(x)$ since $P_{VU}(x)\Alt_3(k(x)) k(x) = \mathbf{v}(x)(\mathbf{w}^T k(x)) \not\equiv 0$.
    \item $d_v = 0$: $\mathbf{v} \in \overline{F}^3 \setminus \{0\}$ is constant; conjugating $V_3$ puts $\mathbf{v} = (1, 0, 0)^T$, so rows $2, 3$ of $P_{VU}$ annihilate $\Alt_3(k)$ and hence lie in $\overline{F} \cdot k^T$ along with $R_{Q, U}$. Row operations concentrate those $3$ rows into $1$ row; covering the three rows of $U_3$, the first row of $V_3$, that one row, and the three columns of $V_3$ gives a $(5, 3)$-compression of $Q$ of size $8 < 9$, a contradiction.
    \item $d_v = 1$: both $\mathbf{v}$ and $\mathbf{w}$ have degree $1$, and $\mathbf{w}(x)^T k(x) \equiv 0$. Splitting $x = (k_1, k_2, k_3, y_1, \dots)$, each $y_j$-coefficient of $\mathbf{w}^T k \equiv 0$ vanishes (so $\mathbf{w}$ depends only on $k$), and writing $\mathbf{w}(k)^T = k^T E$ gives $k^T E k \equiv 0$, so $E$ is alternating in every characteristic ($e_{ii} = 0$ and $e_{ij} + e_{ji} = 0$), i.e., $\mathbf{w}(k)^T = \mathbf{c}^T \Alt_3(k)$ for a constant $\mathbf{c} \in \overline{F}^3 \setminus \{0\}$. Then $(P_{VU}(x) - \mathbf{v}(x) \mathbf{c}^T) \Alt_3(k(x)) \equiv 0$, so $P_{VU}(x) = \mathbf{v}(x) \mathbf{c}^T + \mathbf{a} k(x)^T$ ($\mathbf{a} \in \overline{F}^3$). Conjugating $U_3$ so $\mathbf{c}^T = (1, 0, 0)$ places $\mathbf{v}(x) \mathbf{c}^T$ in column $1$ of $U_3$, while row operations concentrate $\binom{\mathbf{a} k^T}{\lambda k^T}$ into $1$ row; covering the three rows of $U_3$, that one row, and the four columns of $V_3 \sqcup \{\text{col } 1 \text{ of } U_3\}$ gives a $(4, 4)$-compression of $Q$ of size $8 < 9$, a contradiction.
  \end{itemize}
\end{itemize}

\emph{Case $r_{Q_Q} = 3$.} Here $r_{R_Q} \le 6 - 3 = 3$, so $a + b = \ncrk(R_Q) \le M(3) = 4$. By Lemma~\ref{lem:universal-comp}(2)(a), $a + b > 9 - 6 = 3$, so $a + b = 4$, and $b = (a + 2 b) - 4 \ge 6 - \Delta_Q - 4 + 2 \sigma \ge 1 + 2 \sigma$. Checking every pair $(a, b)$ with $a + b = 4$ and $b \ge 1$:
\begin{itemize}[leftmargin=2em]
  \item $(a, b) = (3, 1)$: $b = 1$ forces $\sigma = 0$, and Lemma~\ref{lem:universal-comp}(2)(b) gives $6 + M(2) = 9 \not> 9$, a contradiction.
  \item $(a, b) = (2, 2)$: $b = 2$ forces $\sigma = 0$, and Lemma~\ref{lem:universal-comp}(2)(b) gives $6 + M(1) = 7 \not> 9$, a contradiction.
  \item $(a, b) = (1, 3)$: $b = 3$ forces $\sigma \in \{0, 1\}$, and Lemma~\ref{lem:universal-comp}(2)(b)--(c) gives $6 + M(0) = 6$, $6 + M(1) = 7$, or $6 + M(2) = 9 \not> 9$, a contradiction.
  \item $(a, b) = (0, 4)$: $b = 4$ forces $\sigma \le 1$, and $\crk(Q_u) \le 6 - 4 = 2 < 3 = r_{Q_Q}$ forces $\crk(Q_c) = 1$ and $\sigma = 1$; Lemma~\ref{lem:universal-comp}(2)(c) gives $6 + M(1) = 7 \not> 9$, a contradiction.
\end{itemize}
This proves $M(12) = 20$ and $M(13) = 21$.

\emph{Part (2a): $M(14) \le 24$.}
Suppose $\crk(L) = 14$ and $N := \ncrk(L) - 14 \ge 11$. Since $M(6) = 10 < 11$ and $M(7) = 11$, we have $r_{\min} \ge 7$. If $N \ge 12$, then $r_Q, r_R \ge 8$, contradicting $r_Q + r_R \le 14$; hence $N = 11$, $r_{\min} = 7$, $r_Q = r_R = 7$, $\Delta_Q = 0$, and $q = \ncrk(Q) = 11$. By Lemma~\ref{lem:universal-comp}(1), $(0, 11)$ is the unique minimal compression of $Q$. Applying Lemma~\ref{lem:universal-comp}(2) ($k = 7, q = 11, \Delta_Q = 0$), $\ncrk(Q_Q) = 4 > 3 = M(2)$ gives $r_{Q_Q} \in \{3, 4\}$ and $r_{R_Q} \le 7 - r_{Q_Q} \le 4$. If $r_{Q_Q} = 4$, then $r_{R_Q} \le 3$ gives $a + b \le M(3) = 4 = q - k$, contradicting Lemma~\ref{lem:universal-comp}(2)(a). Hence $r_{Q_Q} = 3$ and $a + b = \ncrk(R_Q) \in \{5, 6\}$ (since $a + b > 4$ and $M(4) = 6$). If $a + b = 6$, then $r_{R_Q} = 4$ and rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d} gives $d^{\mathrm{col}}(R_Q) = 6$, so $R_Q$ admits a $(6, 0)$-compression; applying Lemma~\ref{lem:universal-comp}(2)(a) to $(a, b) = (6, 0)$ yields $6 = a + 2 b \ge k = 7$, a contradiction. Thus $a + b = 5$ and $b = (a + 2 b) - 5 \ge 2 + 2 \sigma$. Checking all $(a, b) \in \{(3, 2), (2, 3), (1, 4), (0, 5)\}$:
\begin{itemize}[leftmargin=2em]
  \item $(3, 2)$: $\sigma = 0$; Lemma~\ref{lem:universal-comp}(2)(b) gives $7 + M(2) = 10 \not> 11$.
  \item $(2, 3)$: $\sigma = 0$; Lemma~\ref{lem:universal-comp}(2)(b) gives $7 + M(1) = 8 \not> 11$.
  \item $(1, 4)$: $\sigma \in \{0, 1\}$; Lemma~\ref{lem:universal-comp}(2)(b)--(c) gives $7 + M(0) = 7$, $7 + M(1) = 8$, or $7 + M(2) = 10 \not> 11$.
  \item $(0, 5)$: $\sigma \le 1$, and $\crk(Q_u) \le 2 < 3$ forces $\crk(Q_c) = 1$ and $\sigma = 1$; Lemma~\ref{lem:universal-comp}(2)(c) gives $7 + M(1) = 8 \not> 11$.
\end{itemize}
Every case contradicts uniqueness, so $M(14) \le 24$.

\emph{Part (2b): $M(16) \le 28$ and $M(17) \le 29$.}
Suppose $r \in \{16, 17\}$ and $N := \ncrk(L) - r \ge 13$. Since $M(7) = 11 < 13$ and $M(8) = 13$, we have $r_{\min} \ge 8$. If $N \ge 14$, then $r_Q, r_R \ge 9$, contradicting $r_Q + r_R \le 17$; hence $N = 13$, $r_{\min} = 8$, and $r_Q, r_R \ge 8$. Up to transposing $L$, $r_Q = 8$ and either $(r, r_R) \in \{(16, 8), (17, 9)\}$ ($\Delta_Q = 0$) or $(r, r_R) = (17, 8)$ ($\Delta_Q = 1$). Since $13 = N \le q := \ncrk(Q) \le M(8) = 13$, we have $q = 13$.

If $\Delta_Q = 0$, Lemma~\ref{lem:universal-comp}(1) makes $(0, 13)$ the unique minimal compression of $Q$. If $\Delta_Q = 1$ ($r = 17, r_Q = r_R = 8$), any minimal compression $(p, q')$ of $Q$ satisfies $p + q' = 13$, $p \le M(c_{12})$, $q' \le M(c_{21})$ with $c_{12} + c_{21} \le 8$, and $p \ge 2 c_{12} - 1$:
\begin{itemize}[leftmargin=2em]
  \item $c_{12} = 0$ gives $(0, 13)$;
  \item $c_{12} = 1$ gives $p = 1$ and $q' \le M(7) = 11$, so $p + q' \le 12 < 13$, impossible;
  \item $c_{12} = 2$ gives $p = 3$ and $c_{21} \le 6$, so $q' \le M(6) = 10$, giving $(3, 10)$ with $\crk(Q_{12}) = 2$ and $\ncrk(Q_{12}) = 3$;
  \item $c_{12} \in \{3, \dots, 8\}$ gives $M(c_{12}) < 2 c_{12} - 1$, impossible.
\end{itemize}
At $(p, q') = (3, 10)$, $Q_{12}$ is equivalent to $(\Alt_3(k) \mid 0)$ on $3$ rows~\cite[Section~3]{Tom26c}, so $R_1 Q_{12} \equiv 0$ forces every row of $R_1$ to be an $\overline{F}$-scalar multiple of $k^T$~\cite[Lemma~3.2]{Tom26c}. Row operations on $R$ put $W R = \bigl(\begin{smallmatrix} \lambda k^T & r_{1, 2} \\ 0 & R_{2, \mathrm{bot}} \end{smallmatrix}\bigr)$ ($\lambda \in \{0, 1\}$). If $\lambda = 0$, then $\crk(R_1) = 0$ gives $8 \le \crk(\mathcal{M}) \le (17 - 8) + 0 - 2 = 7$, impossible. If $\lambda = 1$, then $\crk(R_{2, \mathrm{bot}}) \le r_R - 1 = 7$, so $13 = N \le \ncrk(R) \le 1 + \ncrk(R_{2, \mathrm{bot}}) \le 1 + M(7) = 12$, a contradiction. Thus $(0, 13)$ is the unique minimal compression of $Q$ in both cases $\Delta_Q \in \{0, 1\}$.

Applying Lemma~\ref{lem:universal-comp}(2) ($k = 8, q = 13, \Delta_Q \in \{0, 1\}$), $\ncrk(Q_Q) = 5 > 4 = M(3)$ gives $r_{Q_Q} \ge 4$, so $r_{R_Q} \le 8 - 4 = 4$ and $a + b = \ncrk(R_Q) \le M(4) = 6$. By Lemma~\ref{lem:universal-comp}(2)(a), $a + b > 13 - 8 = 5$, forcing $a + b = 6$ and $r_{R_Q} = 4$. By rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d}, $d^{\mathrm{col}}(R_Q) = 6$, so $R_Q$ admits a $(6, 0)$-compression; applying Lemma~\ref{lem:universal-comp}(2)(a) to $(a, b) = (6, 0)$ yields $6 = a + 2 b \ge k - \Delta_Q \ge 8 - 1 = 7$, a contradiction. Hence $M(16) \le 28$ and $M(17) \le 29$.

\emph{Part (3): Global bound $H_{17}^*(r)$.}
Define $H(r)$ recursively by setting $H(r)$ equal to our established upper bounds for $r \in \{0, \dots, 14, 16, 17\}$ (namely $0, 1, 3, 4, 6, 7, 10, 11, 13, 14, 16, 17, 20, 21, 24$ for $0 \le r \le 14$ and $28, 29$ for $r = 16, 17$) and setting $H(r) := r + H(\lfloor r / 2 \rfloor)$ for $r = 15$ and all $r \ge 18$. By~\cite[Lemma~3.1(2)]{Tom26c} and monotonicity of $M$, we have $M(r) \le r + M(\lfloor r / 2 \rfloor)$ for every $r \ge 1$, so strong induction yields $M(r) \le H(r)$ for every $r \ge 0$. By~\cite[Theorem~1.2(4) and Lemma~2.1]{Tom26c}, every $3$-tensor $T$ whose slice-matrix pencil $M(x)$ has commutative rank $r$ satisfies $\SR_F(T) \le \ncrk_F(M) = \ncrk(M) \le M(r) \le H(r)$.

We verify $H(r) = H_{17}^*(r)$ for all $r \ge 0$ by strong induction. For $0 \le r \le 17$, direct evaluation gives:
\begin{itemize}[leftmargin=2em]
  \item $r = 0, 1, 2, 3$: $H_{17}^*(r) = 0, 1, 3, 4 = H(r)$;
  \item $r = 4, 5$: $I(r; 4, 6) = 1$, $H_{17}^*(r) = 7 - 1 = 6,\; 8 - 1 = 7 = H(r)$;
  \item $r = 6, 7$: all indicators vanish, $H_{17}^*(r) = 10, 11 = H(r)$;
  \item $r = 8, 9, 10, 11$: $I(r; 4, 6) = I(r; 8, 12) = 1$, $H_{17}^*(r) = 13, 14, 16, 17 = H(r)$;
  \item $r = 12, 13$: $I(r; 12, 14) = 1$ (others $0$), $H_{17}^*(r) = 22 - 2 = 20,\; 23 - 2 = 21 = H(r)$;
  \item $r = 14$: $I(r; 14, 15) = 1$ (others $0$), $H_{17}^*(14) = 25 - 1 = 24 = H(14)$;
  \item $r = 15$: all indicators vanish, $H_{17}^*(15) = 26 = 15 + 11 = H(15)$;
  \item $r = 16, 17$: $I(r; 4, 6) = I(r; 8, 12) = I(r; 16, 18) = 1$ (others $0$), $H_{17}^*(r) = 31 - 3 = 28,\; 32 - 3 = 29 = H(r)$.
\end{itemize}
For $r \ge 18$, write $r = 2 q + \varepsilon$ with $q = \lfloor r / 2 \rfloor \ge 9$ and $\varepsilon \in \{0, 1\}$. Then $s_2(r) = s_2(q) + \varepsilon$, so $2 r - s_2(r) = r + (2 q - s_2(q))$, and for every interval $[a, b)$ appearing in $H_{17}^*$ we have $b \le 18 \le r$, whence $I(r; a, b) = I(q; a, b)$. By the induction hypothesis, $H(r) = r + H(q) = r + H_{17}^*(q) = H_{17}^*(r)$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Unconstrained non-commutative rank bounds over an arbitrary field $F$ for $1 \le r \le 24$, comparing the base bound $2 r - s_2(r)$, $H_{12}^*(r)$~\cite{Tom26d}, $H_{13}^*(r)$ (from $M(11) = 17$), $H_{17}^*(r)$ (Theorem~\ref{thm:doubling-drop}), and known lower bounds via direct sums of $E_{1, 1}$, $\Alt_3$, $X(2, 5)$, and $X(3, 7)$. Exact values of $M(r)$ are marked with $=$.}\label{tab:small-m}
\begin{tabular}{@{}rcccccr|rccccc@{}}
\toprule
$r$ & LB & $2r - s_2$ & $H_{12}^*$ & $H_{13}^*$ & $H_{17}^*$ & Save & $r$ & LB & $2r - s_2$ & $H_{12}^*$ & $H_{13}^*$ & $H_{17}^*$ \\
\midrule
 1 &  $1=$ &  1 &  1 &  1 &  1 & 0 & 13 & $21=$ & 23 & 23 & 23 & 21 \\
 2 &  $3=$ &  3 &  3 &  3 &  3 & 0 & 14 & 23    & 25 & 25 & 25 & 24 \\
 3 &  $4=$ &  4 &  4 &  4 &  4 & 0 & 15 & 24    & 26 & 26 & 26 & 26 \\
 4 &  $6=$ &  7 &  6 &  6 &  6 & 1 & 16 & 26    & 31 & 29 & 29 & 28 \\
 5 &  $7=$ &  8 &  7 &  7 &  7 & 1 & 17 & 27    & 32 & 30 & 30 & 29 \\
 6 & $10=$ & 10 & 10 & 10 & 10 & 0 & 18 & 30    & 34 & 32 & 32 & 32 \\
 7 & $11=$ & 11 & 11 & 11 & 11 & 0 & 19 & 31    & 35 & 33 & 33 & 33 \\
 8 & $13=$ & 15 & 13 & 13 & 13 & 2 & 20 & 35    & 38 & 36 & 36 & 36 \\
 9 & $14=$ & 16 & 14 & 14 & 14 & 2 & 21 & 36    & 39 & 37 & 37 & 37 \\
10 & $16=$ & 18 & 16 & 16 & 16 & 2 & 22 & 38    & 41 & 40 & 39 & 39 \\
11 & $17=$ & 19 & 18 & 17 & 17 & 2 & 23 & 39    & 42 & 41 & 40 & 40 \\
12 & $20=$ & 22 & 21 & 21 & 20 & 2 & 24 & 41    & 46 & 45 & 45 & 44 \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Bordered Matrices with Constant-Rank Borders, and \texorpdfstring{$M_{F, 4}(11)$}{M\_\{F,4\}(11)}}\label{sec:border-m4}

We now prove Theorem~\ref{thm:border-dichotomy} and apply it together with an identity derived from $R P^2 Q \equiv 0$ to prove Theorem~\ref{thm:m4-11}.

\begin{proof}[Proof of Theorem~\ref{thm:border-dichotomy}]
(1) Over $\PP^2 := \PP^2_{\overline{F}}$, the constant-rank hypotheses give two short exact sequences of locally free sheaves (with $\cE_R = \cO^{p_R}$ when $k_R = 0$ and $\cK_Q = \cO^{p_Q}$ when $k_Q = 0$):
\[
  0 \longrightarrow \cO(-1)^{k_R} \xrightarrow{\;B\;} \cO^{p_R} \xrightarrow{\;\pi\;} \cE_R \longrightarrow 0, \qquad
  0 \longrightarrow \cK_Q \xrightarrow{\;\iota\;} \cO^{p_Q} \xrightarrow{\;C\;} \cO(1)^{k_Q} \longrightarrow 0.
\]
Viewing $P$ as a sheaf morphism $P : \cO(-1)^{p_Q} \to \cO^{p_R}$, form the induced bundle morphism $\overline{P} := \pi \circ P \circ \iota(-1) : \cK_Q(-1) \to \cE_R$. At a generic point $z \in \PP^2$, $\rank B(z) = k_R$ and $\rank C(z) = k_Q$, so $\rank M(z) = k_R + k_Q + \rank \overline{P}(z)$, giving $\rank(\overline{P}) = \delta$.

\emph{Case $\delta = 0$.} Here $\overline{P} = 0$, so $\pi \circ P : \cO(-1)^{p_Q} \to \cE_R$ vanishes on $\cK_Q(-1)$ and factors uniquely through $C(-1) : \cO(-1)^{p_Q} \twoheadrightarrow \cO^{k_Q}$ as $\pi \circ P = \overline{A} \circ C(-1)$ for some $\overline{A} \in H^0(\PP^2, \cE_R)^{k_Q}$. By the cohomology of projective space~\cite[Chapter~III, Theorem~5.1]{Har77}, $H^1(\PP^2, \cO(d)) = 0$ for every integer $d \in \Z$ over every field. In particular, the long exact sequence of $0 \to \cO(-1)^{k_R} \to \cO^{p_R} \xrightarrow{\pi} \cE_R \to 0$ gives surjectivity of $H^0(\PP^2, \cO^{p_R}) \xrightarrow{\pi_*} H^0(\PP^2, \cE_R)$, lifting $\overline{A}$ to a constant matrix $A \in \Mat_{p_R \times k_Q}(\overline{F})$ with $\pi \circ A = \overline{A}$. Then $\pi \circ (P - A C(-1)) = 0$, so $P - A C(-1)$ factors uniquely through $B : \cO(-1)^{k_R} \hookrightarrow \cO^{p_R}$ via $W \in \Hom(\cO(-1)^{p_Q}, \cO(-1)^{k_R}) = \Mat_{k_R \times p_Q}(\overline{F})$, yielding $P = B W + A C$.

\emph{Case $\delta = 1$.} Here $\im(\overline{P}) \subseteq \cE_R$ is a torsion-free coherent subsheaf of rank $1$. Let $\cL \subseteq \cE_R$ be its saturation, i.e., $\cL := \ker\bigl(\cE_R \to (\cE_R / \im(\overline{P})) / \tors\bigr)$. Because $\cE_R$ is locally free and $\cE_R / \cL$ is torsion-free, $\cL$ is a reflexive rank-$1$ sheaf on the smooth surface $\PP^2$~\cite[Proposition~1.1]{Har80}. By~\cite[Proposition~1.9]{Har80}, every reflexive rank-$1$ sheaf on a smooth variety is locally free; since $\Pic(\PP^2) \cong \Z$, we have $\cL \cong \cO(a)$ for some $a \in \Z$. Thus $\overline{P}$ factors as a composition of two nonzero morphisms
\[
  \cK_Q(-1) \xrightarrow{\;\phi\;} \cO(a) \xrightarrow{\;\psi\;} \cE_R.
\]
Twisting $0 \to \cO(-1)^{k_R} \to \cO^{p_R} \to \cE_R \to 0$ by $-a$ and using $H^1(\PP^2, \cO(-1 - a)) = 0$, the map $H^0(\PP^2, \cO(-a)^{p_R}) \twoheadrightarrow H^0(\PP^2, \cE_R(-a))$ is surjective. Since $0 \neq \psi \in H^0(\PP^2, \cE_R(-a))$, we must have $H^0(\PP^2, \cO(-a)) \neq 0$, so $a \le 0$. Dualizing $0 \to \cK_Q \to \cO^{p_Q} \to \cO(1)^{k_Q} \to 0$ and twisting by $a + 1$ gives $0 \to \cO(a)^{k_Q} \to \cO(a + 1)^{p_Q} \to \cK_Q^\vee(a + 1) \to 0$; using $H^1(\PP^2, \cO(a)) = 0$, the map $H^0(\PP^2, \cO(a + 1)^{p_Q}) \twoheadrightarrow H^0(\PP^2, \cK_Q^\vee(a + 1))$ is surjective. Since $0 \neq \phi \in \Hom(\cK_Q(-1), \cO(a)) = H^0(\PP^2, \cK_Q^\vee(a + 1))$, we must have $H^0(\PP^2, \cO(a + 1)) \neq 0$, so $a \ge -1$. Thus $a \in \{-1, 0\}$.
\begin{itemize}[leftmargin=2em]
  \item If $a = 0$, then $\psi \in H^0(\PP^2, \cE_R)$ lifts to a constant column vector $u \in \overline{F}^{p_R}$, and $\phi \in H^0(\PP^2, \cK_Q^\vee(1))$ lifts to a linear row vector $v^T(t, x, y) \in (\overline{F}[t, x, y]_1)^{1 \times p_Q}$. Set $P_1 := u v^T(t, x, y)$, which is $(1, 0)$-compressible with $\ncrk(P_1) = 1$.
  \item If $a = -1$, then $\psi \in H^0(\PP^2, \cE_R(1))$ lifts to a linear column vector $u(t, x, y) \in (\overline{F}[t, x, y]_1)^{p_R}$, and $\phi \in H^0(\PP^2, \cK_Q^\vee)$ lifts to a constant row vector $v^T \in \overline{F}^{1 \times p_Q}$. Set $P_1 := u(t, x, y) v^T$, which is $(0, 1)$-compressible with $\ncrk(P_1) = 1$.
\end{itemize}
In either case, $\overline{P_1} = (\pi \circ u) \circ (v^T \circ \iota(-1)) = \psi \circ \phi = \overline{P}$, so $\overline{P - P_1} = 0$. The $\delta = 0$ case gives $P - P_1 = B W + A C$, i.e., $P = B W + A C + P_1$. Subtracting $W$ times the last $k_R$ columns of $M$ from the first $p_Q$ columns and $A$ times the last $k_Q$ rows from the first $p_R$ rows transforms $M$ into $\bigl(\begin{smallmatrix} P_1 & B \\ C & 0 \end{smallmatrix}\bigr)$, which is covered by the $k_R$ columns of $B$, the $k_Q$ rows of $C$, and a minimal compression of $P_1$ (size $\delta$), giving $\ncrk(M) \le k_Q + k_R + \delta$.

(2) In~\cite[Lemma~2.2(3)]{Tom26e}, $R_{1, \mathrm{top}}(t, x, y) = \bigl(-J_Q (\widetilde{R}^*_{\mathrm{right}}(x, y) \;\; 0_{r_{1Q} \times z_{0Q}}) \;\big|\; t J_Q + E_Q(x, y)\bigr)$, where $J_Q \in \Mat_{k_Q \times r_{1Q}}(\overline{F})$ has full row rank $k_Q$ and $\widetilde{R}^*_{\mathrm{right}}(x, y) = \bigoplus_{i = 1}^{m_{1Q}} L_{\varepsilon_i}(x, y)$ has full row rank $r_{1Q}$ at every nonzero $(x_0, y_0) \in \overline{F}^2 \setminus \{0\}$. Let $u \in \overline{F}^{k_Q}$ satisfy $u^T R_{1, \mathrm{top}}(t_0, x_0, y_0) = 0$ for some $(t_0, x_0, y_0) \neq (0, 0, 0)$:
\begin{itemize}[leftmargin=2em]
  \item if $(x_0, y_0) \neq (0, 0)$, the left block gives $u^T J_Q \widetilde{R}^*_{\mathrm{right}}(x_0, y_0) = 0$, so $u^T J_Q = 0$ and $u = 0$;
  \item if $(x_0, y_0) = (0, 0)$ (so $t_0 \neq 0$), the right block gives $t_0 u^T J_Q = 0$, so $u = 0$.
\end{itemize}
Hence $R_{1, \mathrm{top}}$ has constant row rank $k_Q$ on all of $\PP^2_{\overline{F}}$. Symmetrically, via~\cite[Lemma~2.3(1)]{Tom26e} and the invertible linear coordinate change between $(t', x', y')$ and $(t, x, y)$, $Q_{2b, 1L}$ has constant column rank $k_R'$ on all of $\PP^2_{\overline{F}}$.

For the core submatrix $\widetilde{\mathcal{N}} = \bigl(\begin{smallmatrix} P_{2b, 1} & Q_{2b, 1L} \\ R_{1, \mathrm{top}} & 0 \end{smallmatrix}\bigr)$,~\cite[Lemma~2.3(5)]{Tom26e} gives $\crk(\widetilde{\mathcal{N}}) \le r_{1Q} + r_{1R}'$, so $\delta := \crk(\widetilde{\mathcal{N}}) - (k_Q + k_R') \le (r_{1Q} - k_Q) + (r_{1R}' - k_R') \le 1$. By part~(1), $\ncrk(\widetilde{\mathcal{N}}) \le k_Q + k_R' + \delta \le r_{1Q} + r_{1R}'$. Combining this with $N - a \le \ncrk(\widetilde{\mathcal{N}})$ and $a = r - (s_Q + r_{1Q}) - (s_R' + r_{1R}')$ yields $N \le a + r_{1Q} + r_{1R}' = r - s_Q - s_R'$.

(3) Over any field $F$ and any $(t_0, x_0, y_0) \in \overline{F}^3 \setminus \{0\}$, $B_0(t_0, x_0, y_0)$ has rank $2$: if $t_0 \neq 0$ its top $2 \times 2$ minor is $t_0^2 \neq 0$; if $t_0 = 0$ and $x_0 \neq 0$ its middle $2 \times 2$ minor is $x_0^2 \neq 0$; if $t_0 = x_0 = 0$ and $y_0 \neq 0$ its bottom $2 \times 2$ minor is $y_0^2 \neq 0$. Thus $B = \diag(B_0, B_0)$ and $C = \diag(B_0^T, B_0^T)$ have constant rank $k_R = k_Q = 4$ on $\PP^2_{\overline{F}}$.

At every $(t_0, x_0, y_0) \in \overline{F}^3 \setminus \{0\}$, $\ker C(t_0, x_0, y_0) = K_0 \oplus K_0$, where $K_0 := \ker B_0(t_0, x_0, y_0)^T \subseteq \overline{F}^4$ has dimension $4 - 2 = 2$. For every $(u_1, u_2) \in K_0 \oplus K_0$, we have $t_0 u_1 + x_0 u_2 \in K_0$, and therefore
\[
  P(t_0, x_0, y_0) \binom{u_1}{u_2} = \binom{I_4}{C_2}(t_0 u_1 + x_0 u_2) \in \binom{I_4}{C_2}(K_0),
\]
a subspace of dimension at most $\dim K_0 = 2$. Hence $\rank M(t_0, x_0, y_0) \le \rank B + \rank C + \rank(P|_{\ker C}) \le 4 + 4 + 2 = 10$, giving $\crk_F(M) \le 10$. Conversely, at $(t, x, y) = (1, 0, 1)$, deleting rows $\{1, 2\}$ and columns $\{5, 6\}$ leaves a $10 \times 10$ integer submatrix of $M(1, 0, 1)$ whose determinant over $\Z$ equals $+1$ (each row of $M(1, 0, 1)$ has at most three nonzero entries, all equal to $1$, and exact Bareiss elimination over $\Z$ gives $+1$). Hence $\crk_F(M) = 10 = k_Q + k_R + 2$ ($\delta = 2$) over every field $F$.

Finally, evaluate the $2 \times 2$ block blow-up $M(R_t, R_x, R_y) \in \Mat_{24 \times 24}(\Z)$ at the symmetric matrices
\[
  R_t := \begin{pmatrix} 1 & 0 \\ 0 & 1 \end{pmatrix}, \qquad
  R_x := \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \qquad
  R_y := \begin{pmatrix} 0 & 1 \\ 1 & 1 \end{pmatrix}.
\]
Because $R_t = I_2$, subtracting $C_2 \otimes I_2$ times block rows $\{1, \dots, 4\}$ from block rows $\{5, \dots, 8\}$ zeroes the entire $(5..8) \times (1..8)$ submatrix of $P(R_t, R_x, R_y)$ and puts $B_0(R_t, R_x, R_y)$ on $(5..8) \times (11..12)$ alongside $-(C_2 \otimes I_2) B_0(R_t, R_x, R_y)$ on $(5..8) \times (9..10)$. Because $R_t, R_x, R_y$ are all symmetric, $D := B_0(R_t, R_x, R_y) \in \Mat_{8 \times 4}(\Z)$ satisfies $B_0^T(R_t, R_x, R_y) = D^T$. Eliminating block column $1$ with the top-left pivot $I_8$ leaves the exact $16 \times 16$ integer Schur complement
\[
  \begin{pmatrix}
    0 & -(C_2 \otimes I_2) D & D \\
    -D^T (I_4 \otimes R_x) & -D^T D & 0 \\
    D^T & 0 & 0
  \end{pmatrix}
\]
on rows $(5..8, 9..10, 11..12)$ and columns $(5..8, 9..10, 11..12)$, whose determinant over $\Z$ equals $+1$ (hence $\det_{\Z} M(R_t, R_x, R_y) = +1$). Thus $M(R_t, R_x, R_y)$ is invertible over every field $F$, so~\cite[Theorem~1.1(1)]{Tom26c} gives $2\ncrk_F(M) \ge \rank_F M(R_t, R_x, R_y) = 24$, i.e., $\ncrk_F(M) = 12 = k_Q + k_R + 4 > k_Q + k_R + 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:m4-11}]
Since $M_{F, 4}(11) \ge M_{F, 3}(11) = 16$~\cite[Theorem~1.4(2)]{Tom26c}, it suffices (via~\cite[Lemma~2.1]{Tom26c}) to rule out a $4$-dimensional space $L \subseteq \Mat_{c \times b}(\overline{F})$ with $r = \crk(L) = 11$ and $\ncrk(L) \ge 17$, i.e., $N := \ncrk(L) - 11 \ge 6$. By~\cite[Theorem~1.1(1)]{Tom26e}, $\ncrk(L) \le \lfloor \frac{259}{162} \cdot 11 \rfloor = 17$, so $N = 6 > \frac{11}{2}$. By~\cite[Theorem~1.3(1)]{Tom26e}, $\dim Q = \dim R = 3$, and~\cite[Lemmas~2.2 and~2.3]{Tom26e} apply on both sides.

\emph{Step 1: Restricting $(r_Q, r_R)$ to $(5, 5)$.}
From $6 = N \le \frac{3}{2} r_Q, \frac{3}{2} r_R$, we have $r_Q, r_R \ge 4$; from $r_Q + r_R \le 11$ and~\cite[Lemma~2.2(3), eq.~(2)]{Tom26e} ($30 = 5 N \le 33 \pm 3(r_Q - r_R)$, so $|r_Q - r_R| \le 1$), up to transposing $L$ the only candidate pairs are $(4, 4)$, $(4, 5)$, $(5, 6)$, and $(5, 5)$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Pair $(4, 4)$.} On $Q$ ($r_Q = 4, N = 6$),~\cite[Lemma~2.2(2)]{Tom26e} gives $r_{1Q} \ge 6 - 4 = 2$ and $m_{1Q} + z_{0Q} \ge r_{Q_Q} \ge 2$, while $r_{1Q} + m_{1Q} + z_{0Q} = s_Q \le 4$; hence $r_{1Q} = 2$, $m_{1Q} + z_{0Q} = 2$, $s_Q = 4$, and $p_Q^* = 6$. By~\cite[Lemma~2.2(3)]{Tom26e}, $12 = 2 N \le 3 r_R - k_Q = 12 - k_Q$ forces $k_Q = 0$, so $N \le k_Q + r - p_Q^* = 0 + 11 - 6 = 5 < 6$, a contradiction.
  \item \emph{Pair $(4, 5)$.} As above, $r_Q = 4$ gives $r_{1Q} = 2$, $m_{1Q} + z_{0Q} = 2$, $s_Q = 4$, $p_Q^* = 6$, and $q_Q^* = 0$ (hence $k_R' = 0$). From $12 = 2 N \le 3(11 - 5 + k_Q - 4) = 6 + 3 k_Q$ and $k_Q \le r_{1Q} = 2$, we get $k_Q = r_{1Q} = 2$. Then $r_R' \le 5 - 2 = 3$ and $\ncrk(R_{2, \mathrm{bot}}) \ge 6 - 2 = 4$, forcing $r_R' = 3$ and $\ncrk(R_{2, \mathrm{bot}}) = 4$. Applying~\cite[Lemma~2.2(2)]{Tom26e} to $R_{2, \mathrm{bot}}^T$ gives $r_{1R}' \ge 1$, $m_{1R}' + z_{0R}' \ge r_{R_R}' \ge 1$, and $s_R' = r_{1R}' + m_{1R}' + z_{0R}' \le 3$; the tuple $(r_{1R}', m_{1R}', z_{0R}') = (2, 1, 0)$ is excluded because its single block $L_2$ has $m_{1R}^{(1)'} = 0$, contradicting $1 \le r_{R_R}' \le m_{1R}^{(1)'} + z_{0R}' = 0$. Hence $r_{1R}' = 1$ and $s_R' \in \{2, 3\}$. Since $(r_{1Q} - k_Q) + (r_{1R}' - k_R') = 0 + 1 = 1$, Theorem~\ref{thm:border-dichotomy}(2) gives $6 = N \le 11 - 4 - s_R' \le 5$, a contradiction.
  \item \emph{Pair $(5, 6)$.} By~\cite[Lemma~2.2(3)]{Tom26e}, $12 = 2 N \le 3(11 - 6 + k_Q - s_Q) = 15 + 3(k_Q - s_Q)$ gives $s_Q - k_Q \le 1$. Since $s_Q - k_Q \ge s_Q - r_{1Q} = m_{1Q} + z_{0Q} \ge r_{Q_Q} \ge N - r_Q = 1$, equality holds everywhere: $r_{Q_Q} = 1$, $m_{1Q} + z_{0Q} = 1$, $k_Q = r_{1Q}$, and $\crk(\mathcal{M}) = 4$. By rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d} on $\mathcal{M}$, $d^{\mathrm{col}}(\mathcal{M}) = 6$, so~\cite[Lemma~2.2(3)]{Tom26e} gives $d_Q \le p_Q^* - k_Q + 6 = s_Q + 6$. On the other hand,~\cite[Lemma~2.1]{Tom26d} at $(d_Q, 0)$ gives $12 \le 3(11 - 6 - 10 + d_Q)$, so $d_Q \ge 9$, $s_Q \ge 3$, and $r_{1Q} = s_Q - 1 \ge 2$. Since $m_{1Q} + z_{0Q} = 1$ and $r_{1Q} \ge 2$, we must have $m_{1Q} = 1$ and $z_{0Q} = 0$, so the sole block $L_{\varepsilon_1}$ has $\varepsilon_1 = r_{1Q} \ge 2$, giving $m_{1Q}^{(1)} = 0$ and contradicting $1 = r_{Q_Q} \le m_{1Q}^{(1)} + z_{0Q} = 0$~\cite[Lemma~2.2(2)]{Tom26e}.
\end{itemize}

\emph{Step 2: Reducing Pair $(5, 5)$ to $r_{1Q} = r_{1R}' = 1$.}
Now $r_Q = r_R = 5$, and~\cite[Lemma~2.1]{Tom26d} at $(d_Q, 0)$ and $(0, d_R)$ gives $12 \le 3(11 - 5 - 10 + d_Q)$, so $d_Q, d_R \ge 8$. On $Q$, $r_{1Q} \ge N - r_Q = 1$, $r_{Q_Q} \ge 1$, and $12 \le 3(11 - 5 + k_Q - s_Q)$ gives $s_Q - k_Q \le 2$, so $m_{1Q} + z_{0Q} = s_Q - r_{1Q} \le s_Q - k_Q \le 2$. Suppose $r_{1Q} \ge 2$. Since $r_{Q_Q} \le m_{1Q}^{(1)} + z_{0Q}$ forbids $(m_{1Q}, z_{0Q}) = (1, 0)$, we must have $m_{1Q} + z_{0Q} = 2$, hence $k_Q = r_{1Q} \ge 2$ and $s_Q = r_{1Q} + 2 \in \{4, 5\}$ ($r_{1Q} \in \{2, 3\}$):
\begin{itemize}[leftmargin=2em]
  \item if $k_Q = r_{1Q} = 2$, then $s_Q = 4$, $p_Q^* = 6$, $r_R' \le 3$, and $\ncrk(R_{2, \mathrm{bot}}) \ge 4$, forcing $r_R' = 3$, $\ncrk(R_{2, \mathrm{bot}}) = 4$, $r_{1R}' = 1$, and $s_R' \in \{2, 3\}$ (as in Pair $(4, 5)$); then $(r_{1Q} - k_Q) + (r_{1R}' - k_R') = 1 - k_R' \le 1$, so Theorem~\ref{thm:border-dichotomy}(2) gives $6 = N \le 11 - 4 - s_R' \le 5$, a contradiction;
  \item if $k_Q = r_{1Q} = 3$, then $s_Q = 5$, $p_Q^* = 8$, $r_R' \le 2$, and $\ncrk(R_{2, \mathrm{bot}}) \ge 3$, forcing $r_R' = 2$, $\ncrk(R_{2, \mathrm{bot}}) = 3$, $r_{1R}' = 1$, and $s_R' = 2$; then $(r_{1Q} - k_Q) + (r_{1R}' - k_R') \le 1$, so Theorem~\ref{thm:border-dichotomy}(2) gives $6 \le 11 - 5 - 2 = 4$, a contradiction.
\end{itemize}
Hence $r_{1Q} = 1$ ($m_{1Q} = m_{1Q}^{(1)} = 1$), $z_{0Q} \in \{0, 1\}$, $s_Q = 2 + z_{0Q} \in \{2, 3\}$, $p_Q^* = 3 + z_{0Q} \in \{3, 4\}$, $q_Q^* = 3 - z_{0Q} \in \{2, 3\}$, and $k_Q \in \{0, 1\}$ (with $k_Q = 1$ whenever $z_{0Q} = 1$, since $s_Q - k_Q \le 2$).

On $R_{2, \mathrm{bot}}^T$, set $N_{\mathrm{bot}} := N - k_Q = 6 - k_Q$. If $k_Q = 0$, then $R_1 \equiv 0$, so $R = (0 \mid R_{2, \mathrm{bot}})$ and $r_R' = \crk(R_{2, \mathrm{bot}}) = r_R = 5$; if $k_Q = 1$, then $10 = 2(6 - 1) \le 3 r_R'$ and $r_R' \le 5 - 1 = 4$ force $r_R' = 4$. Thus $r_R' = 5 - k_Q$ and $N_{\mathrm{bot}} - r_R' = 1$ in both cases. Therefore $r_{1R}' \ge 1$, $r_{R_R}' \ge 1$, and $\crk(\mathcal{N}_{\mathrm{BIG}}) \le 11 - 5 + k_R' - s_R' = 6 + k_R' - s_R'$ gives $12 \le 3(6 + k_R' - s_R')$, i.e., $s_R' - k_R' \le 2$ and $m_{1R}' + z_{0R}' \le 2$. If $r_{1R}' \ge 2$, then $r_{R_R}' \le m_{1R}^{(1)'} + z_{0R}'$ forbids $(m_{1R}', z_{0R}') = (1, 0)$, forcing $m_{1R}' + z_{0R}' = 2$, $k_R' = r_{1R}'$, and $s_R' = r_{1R}' + 2 \ge 4$; then $(r_{1Q} - k_Q) + (r_{1R}' - k_R') = 1 - k_Q \le 1$, and Theorem~\ref{thm:border-dichotomy}(2) gives $6 = N \le 11 - s_Q - s_R' \le 11 - 2 - 4 = 5$, a contradiction.

Hence $r_{1R}' = 1$ ($m_{1R}' = m_{1R}^{(1)'} = 1$), $z_{0R}' \in \{0, 1\}$, $s_R' = 2 + z_{0R}' \in \{2, 3\}$, $p_R'^* = 3 + z_{0R}' \in \{3, 4\}$, and $k_R' \in \{0, 1\}$ (with $k_R' = 1$ whenever $z_{0R}' = 1$, since $s_R' - k_R' \le 2$). Moreover, if $z_{0Q} = z_{0R}' = 1$, then $k_Q = k_R' = 1$ and~\cite[Proposition~3.1]{Tom26e} gives $6 = N \le 11 - 3 - 3 = 5$, a contradiction. Thus $a = 11 - p_Q^* - p_R'^* \in \{4, 5\}$, leaving four cases.

\emph{Step 3: Eliminating the four remaining cases of Pair $(5, 5)$.}

\emph{Case 1: $k_Q = 0$ (so $z_{0Q} = 0, s_Q = 2, p_Q^* = 3, q_Q^* = 3$).}
Here $R_1 \equiv 0$, so $R = (0_{S_1} \mid R_2)$ lives entirely on $S_2$ ($8$ columns), and $Q_{12} = \Alt_3(k_1)$ on $S_1$ (as in~\cite[Section~3, proof of Theorem~1.1(2)]{Tom26e}). The residual matrix $\mathcal{M} = (P_{21} \mid Q_{21})$ ($8 \times 6$) has $\dim \mathcal{M} \le 3$, $\crk(\mathcal{M}) \le 11 - 5 + 0 - 2 = 4$, and $\ncrk(\mathcal{M}) = 6$, so $\crk(\mathcal{M}) = 4$ and rank-$4$ rigidity~\cite[Theorem~1.2(1)]{Tom26d} gives $d^{\mathrm{col}}(\mathcal{M}) = 6$. Split $S_2 = V_6 \oplus W_2$ ($\dim V_6 = 6, \dim W_2 = 2$) so that $P_{21}$ and $Q_{21}$ vanish on $W_2$, and write $R_2 = (R_{V_6} \mid R_{W_2})$. From $R Q \equiv 0$ and $R P Q \equiv 0$ (with $R_1 \equiv 0$), $R_{V_6}$ annihilates both $Q_{21}|_{V_6}$ and $P_{21}|_{V_6} \Alt_3(k_1)$ inside $V_6 \cong \overline{F}^6$. Multiplying $\mathcal{M}_0 := \mathcal{M}|_{V_6}$ ($6 \times 6$, $\crk = 4, \ncrk = 6$) on the right by $\diag(\Alt_3(k_1), I_3)$ (whose kernel has dimension $1$) gives $\crk(P_{21}|_{V_6} \Alt_3(k_1) \mid Q_{21}|_{V_6}) \ge 4 - 1 = 3$, hence $\crk(R_{V_6}) \le 6 - 3 = 3$. Conversely, since $W_2$ has $2$ columns and $\crk(R) = 5$, $\crk(R_{V_6}) \ge 5 - 2 = 3$, so $\crk(R_{V_6}) = 3$. Covering $W_2$ ($2$ columns) plus a minimal compression of $R_{V_6}$ gives $6 = N \le \ncrk(R) \le 2 + \ncrk(R_{V_6}) \le 2 + 4 = 6$, so $\ncrk(R_{V_6}) = 4$ and $\dim R_{V_6} = 3$.

Apply~\cite[Lemma~2.2(1)--(2)]{Tom26e} to $R_{V_6}^T \subseteq \Mat_{6 \times (c - 11)}(\overline{F})$ ($\crk = 3, \ncrk = 4, \dim = 3$). As in~\cite[Section~3, proof of Theorem~1.1(2)]{Tom26e}, only two subcases arise:
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase 1a ($(m_1', r_1', z_0') = (1, 1, 1)$):} $R_{V_6}$ vanishes outside a $4$-dimensional coordinate block $C_4 \subseteq V_6$. Since $d_Q \ge 8$, $Q_{21}|_{C_4} \not\equiv 0$ (otherwise $Q_{21}$ lives only on $V_6 \setminus C_4$ of dimension $2$, giving $d_Q \le 3 + 2 = 5 < 8$). Taking a primitive polynomial generator of the $1$-dimensional right kernel $\ker(R_{V_6}|_{C_4})$ as in~\cite[Section~3, proof of Theorem~1.1(2), Subcase~I]{Tom26e}, splitting $C_4 = B_3 \sqcup \{7\}$ aligns that kernel to $\mathbf{k}_0 = (k_1^T, 0)^T$ (as $\mathrm{span}(k') = \mathrm{span}(t, x, y) = \mathrm{span}(k_1)$), with rows of $R_{V_6}|_{C_4}$ reduced to $(\Alt_3(k_1) \mid \mathbf{c}_7)$ and $(0 \mid \ell)$ ($\ell \not\equiv 0$). Then $R_{V_6} P_{21} \Alt_3(k_1) \equiv 0$ gives $P_{7, S_1} = a_7 k_1^T$ and $P_{B_3, S_1} = \mathbf{a}' k_1^T + k_1 \mathbf{w}^T$, while $R_{V_6} Q_{21} \equiv 0$ reduces the $3$ columns of $Q_{21}$ on $C_4$ to one nonzero column $(k_1^T, 0)^T$ and two zero columns. Subtracting $\mathbf{w}^T$ times that column of $Q_{21}$ from columns $S_1$ of $\mathcal{M}_0$ leaves rows $C_4$ of $\mathcal{M}_0$ with at most $1$ nonzero row ($\binom{\mathbf{a}'}{a_7} k_1^T$) on $S_1$ and $1$ nonzero column on $Q_{21}$; covering the two rows of $V_6 \setminus C_4$, that one row, and that one column gives a $(3, 1)$-compression of $\mathcal{M}_0$ of size $4 < 6$, a contradiction.
  \item \emph{Subcase 1b ($(m_1', r_1', z_0') = (1, 1, 0)$):} $R_{V_6}$ is block upper-triangular on $V_6 = B_2 \sqcup B_3$ ($3 + 3$ rows) with bottom $3$ rows $(0 \mid \Alt_3(k_1))$. Since $d_Q \ge 8$, $Q_{21}|_{B_3} \not\equiv 0$ (otherwise $d_Q \le 3 + 3 = 6 < 8$). From $\Alt_3(k_1) Q_{21}|_{B_3} \equiv 0$ and $\Alt_3(k_1) P_{B_3, S_1} \Alt_3(k_1) \equiv 0$, column operations reduce $Q_{21}|_{B_3}$ to one column $k_1$ and two zero columns, and $P_{B_3, S_1} = \mathbf{a}' k_1^T + k_1 \mathbf{w}^T$. Subtracting $\mathbf{w}^T$ times that column of $Q_{21}$ from columns $S_1$ of $\mathcal{M}_0$ leaves rows $B_3$ of $\mathcal{M}_0$ covered by $1$ row ($\mathbf{a}' k_1^T$) and $1$ column; together with rows $B_2$ ($3$ rows), this gives a $(4, 1)$-compression of $\mathcal{M}_0$ of size $5 < 6$, a contradiction.
\end{itemize}

\emph{Case 2: $k_Q = 1$ and $k_R' = 0$ (so $z_{0R}' = 0, s_R' = 2, p_R'^* = 3, q_R'^* = 2$, $z_{0Q} \in \{0, 1\}$, $p_Q^* + a = 8$).}
Here $Q_{2b, 1} \equiv 0$, so $Q$ vanishes on $S_{2b}$ ($3$ rows) and $R_{2b, \mathrm{bot}, 2} = \Alt_3(k')$ ($3 \times 3$ on $S_{2b}$). Thus
\[
  \mathcal{N}_{\mathrm{BIG}} = \begin{pmatrix} P_{2b, 1} & P_{2b, 2a} \\ R_{1, \mathrm{top}} & R_{2a, \mathrm{top}} \\ 0 & R_{2a, \mathrm{bot}, 1} \end{pmatrix}
\]
($6 \times 8$, $\dim \le 3$) has $\ncrk(\mathcal{N}_{\mathrm{BIG}}) = 6$ and $\crk(\mathcal{N}_{\mathrm{BIG}}) \le 11 - 5 + 0 - 2 = 4$, hence $\crk(\mathcal{N}_{\mathrm{BIG}}) = 4$. By rank-$4$ rigidity, $d^{\mathrm{row}}(\mathcal{N}_{\mathrm{BIG}}) = 6$, so $S_1 \sqcup S_{2a} = U_6 \oplus W_2$ ($\dim U_6 = 6, \dim W_2 = 2$) with $\mathcal{N}_{\mathrm{BIG}}$ vanishing on $W_2$. Write $R = (R_{U_6} \mid 0_{W_2} \mid R_{S_{2b}})$ and $Q = (Q_{U_6}; Q_{W_2}; 0_{S_{2b}})$. From $R Q \equiv 0$ and $(W R) P Q \equiv 0$ on $R_{2b, \mathrm{bot}, 2} = \Alt_3(k')$ (since $Q$ vanishes on $S_{2b}$ and $P_{2b, W_2} \equiv 0$), $Q_{U_6}$ is annihilated on the left by both $R_{U_6}$ and $\Alt_3(k') P_{2b, U_6}$ inside $U_6 \cong \overline{F}^6$. Multiplying $\mathcal{N}_0 := \mathcal{N}_{\mathrm{BIG}}|_{U_6}$ ($6 \times 6$, $\crk = 4, \ncrk = 6$) on the left by $\diag(\Alt_3(k'), I_3)$ gives $\crk\binom{\Alt_3(k') P_{2b, U_6}}{R_{U_6}} \ge 3$, so $\crk(Q_{U_6}) \le 3$, while $\crk(Q) = 5$ and $\dim W_2 = 2$ give $\crk(Q_{U_6}) = 3$, $\ncrk(Q_{U_6}) = 4$, and $\dim Q_{U_6} = 3$. Because $d_R \ge 8$ rules out $R_{U_6}$ vanishing on any $4$- or $3$-dimensional block of $U_6$ (which would give $d_R \le 2 + 3 = 5$ or $3 + 3 = 6 < 8$), the transpose of Subcases~1a and~1b applied to $\mathcal{N}_0^T$ and $Q_{U_6}$ yields a compression of $\mathcal{N}_0$ of size at most $5 < 6$, a contradiction.

\emph{Case 3: $k_Q = k_R' = 1$ and $a = 4$ (so $\{z_{0Q}, z_{0R}'\} = \{0, 1\}$).}
Since $k_Q = r_{1Q} = 1$ and $k_R' = r_{1R}' = 1$,~\cite[Proposition~3.1]{Tom26e} gives constant matrices $W_1 \in \Mat_{1 \times p_Q^*}(\overline{F})$ and $A_1 \in \Mat_{p_R'^* \times 1}(\overline{F})$ with $P_{2b, 1} = Q_{2b, 1L} W_1 + A_1 R_{1, \mathrm{top}}$. Set $\widetilde{P}_{2a, 1} := P_{2a, 1} - Q_{2a, 1L} W_1$ ($4 \times p_Q^*$) and $\widetilde{P}_{2b, 2a} := P_{2b, 2a} - A_1 R_{2a, \mathrm{top}}$ ($p_R'^* \times 4$).
\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase 3a ($z_{0Q} = 0, z_{0R}' = 1$, so $p_Q^* = 3, q_Q^* = 3, p_R'^* = 4, q_R'^* = 1$):} Subtracting $W_1$ times column $Q_{2b, 1L}$ from columns $S_1$ and $A_1$ times row $(R_{1, \mathrm{top}} \mid R_{2a, \mathrm{top}} \mid 0)$ from rows $S_{2b}$ inside $\mathcal{N}_{\mathrm{BIG}}$ zeroes $P_{2b, 1}$ while preserving $\ncrk(\mathcal{N}_{\mathrm{BIG}}) \ge 6$. Covering the single row $(R_{1, \mathrm{top}} \mid R_{2a, \mathrm{top}} \mid 0)$ leaves the $5 \times 5$ submatrix
  \[
    \mathcal{H} := \begin{pmatrix} \widetilde{P}_{2b, 2a} & Q_{2b, 1L} \\ R_{2a, \mathrm{bot}, 1} & 0 \end{pmatrix}
  \]
  (formed by the four rows of $S_{2b}$ and the row $R_{2a, \mathrm{bot}, 1}$, and by the four columns of $S_{2a}$ and the column $Q_{2b, 1L}$) with $\ncrk(\mathcal{H}) \ge 5$ and $\dim \mathcal{H} \le 3$. Now $Q_{2a, 1R}$ ($4 \times 2$) has $\crk(Q_{2a, 1R}) = 2$ (if $\le 1$, then $\ncrk(Q) \le p_Q^* + k_R' + \ncrk(Q_{2a, 1R}) \le 3 + 1 + 1 = 5 < 6$). Moreover, $R_{2a, \mathrm{bot}, 1} Q_{2a, 1R} \equiv 0$, and on rows $R_{2b, \mathrm{bot}, 2}$ and columns $Q_{21, R}$ (where $Q_{2b, 1R} \equiv 0$), $(W R) P Q \equiv 0$ together with $R_{2b, \mathrm{bot}, 2} P_{2b, 1} = R_{2b, \mathrm{bot}, 2} A_1 R_{1, \mathrm{top}}$ and $R_{1, \mathrm{top}} Q_{1, R} = -R_{2a, \mathrm{top}} Q_{2a, 1R}$ yields
  \[
    R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} Q_{2a, 1R} \equiv 0.
  \]
  Since $R_{2b, \mathrm{bot}, 2}$ has $p_R'^* = 4$ columns and $\crk(R_{2b, \mathrm{bot}, 2}) = s_R' = 3$, $\ker_{\overline{F}(t, x, y)}(R_{2b, \mathrm{bot}, 2})$ is $1$-dimensional, spanned by $Q_{2b, 1L} \not\equiv 0$. For $2$ linearly independent columns $v_1, v_2$ of $Q_{2a, 1R}$ over $\overline{F}(t, x, y)$, we have $R_{2a, \mathrm{bot}, 1} v_j = 0$ and $\widetilde{P}_{2b, 2a} v_j = \lambda_j Q_{2b, 1L}$, so $\binom{v_1}{-\lambda_1}, \binom{v_2}{-\lambda_2} \in \ker(\mathcal{H})$. Hence $\crk(\mathcal{H}) \le 5 - 2 = 3$, giving $\ncrk(\mathcal{H}) \le M_{F, 3}(3) = 4 < 5$, a contradiction.
  \item \emph{Subcase 3b ($z_{0Q} = 1, z_{0R}' = 0$, so $p_Q^* = 4, q_Q^* = 2, p_R'^* = 3, q_R'^* = 2$):} Symmetrically, inside $\mathcal{M}$ at $(p_Q^*, q_Q^*) = (4, 2)$, subtracting $W_1$ times column $Q_{21, L}$ from columns $S_1$ and $A_1$ times row $R_{1, \mathrm{top}}$ from rows $S_{2b}$ zeroes $P_{2b, 1}$; covering the single column $Q_{21, L}$ leaves the $5 \times 5$ submatrix
  \[
    \mathcal{H}' := \begin{pmatrix} \widetilde{P}_{2a, 1} & Q_{2a, 1R} \\ R_{1, \mathrm{top}} & 0 \end{pmatrix}
  \]
  (formed by the four rows of $S_{2a}$ and the row $R_{1, \mathrm{top}}$, and by the four columns of $S_1$ and the column $Q_{2a, 1R}$) with $\ncrk(\mathcal{H}') \ge 5$ and $\dim \mathcal{H}' \le 3$. Here $R_{2a, \mathrm{bot}, 1}$ ($2 \times 4$) has $\crk(R_{2a, \mathrm{bot}, 1}) = 2$ (if $\le 1$, then $\ncrk(R_{2, \mathrm{bot}}) \le p_R'^* + 1 = 4 < 5 = N - k_Q$), $R_{2a, \mathrm{bot}, 1} Q_{2a, 1R} \equiv 0$, and $(W R) P Q \equiv 0$ on rows $R_{2a, \mathrm{bot}, 1}$ and columns $Q_{12}$ together with $P_{2b, 1} Q_{12} = Q_{2b, 1L} W_1 Q_{12}$ and $R_{2b, \mathrm{bot}, 1} Q_{2b, 1L} = -R_{2a, \mathrm{bot}, 1} Q_{2a, 1L}$ yields
  \[
    R_{2a, \mathrm{bot}, 1} \widetilde{P}_{2a, 1} Q_{12} \equiv 0.
  \]
  Since $Q_{12}$ has $p_Q^* = 4$ rows and $\crk(Q_{12}) = s_Q = 3$, $\ker^{\mathrm{left}}_{\overline{F}(t, x, y)}(Q_{12})$ is $1$-dimensional, spanned by $R_{1, \mathrm{top}} \not\equiv 0$. For $2$ linearly independent rows $u_1^T, u_2^T$ of $R_{2a, \mathrm{bot}, 1}$, we have $u_j^T Q_{2a, 1R} = 0$ and $u_j^T \widetilde{P}_{2a, 1} = \mu_j R_{1, \mathrm{top}}$, giving $2$ linearly independent left-kernel vectors $(u_j^T, -\mu_j)$ of $\mathcal{H}'$. Hence $\crk(\mathcal{H}') \le 5 - 2 = 3$, giving $\ncrk(\mathcal{H}') \le 4 < 5$, a contradiction.
\end{itemize}

\emph{Case 4: $k_Q = k_R' = 1$ and $a = 5$ (so $z_{0Q} = z_{0R}' = 0, p_Q^* = p_R'^* = 3, q_Q^* = 3, q_R'^* = 2$).}
Again~\cite[Proposition~3.1]{Tom26e} gives $P_{2b, 1} = Q_{2b, 1L} W_1 + A_1 R_{1, \mathrm{top}}$ with $\widetilde{P}_{2a, 1} := P_{2a, 1} - Q_{2a, 1L} W_1$ ($5 \times 3$) and $\widetilde{P}_{2b, 2a} := P_{2b, 2a} - A_1 R_{2a, \mathrm{top}}$ ($3 \times 5$). Just as in Case~3, we have:
\begin{enumerate}[label=(\roman*)]
  \item $R_{2a, \mathrm{bot}, 1} \widetilde{P}_{2a, 1} Q_{12} \equiv 0$ and $R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} Q_{2a, 1R} \equiv 0$;
  \item covering row $(R_{1, \mathrm{top}} \mid R_{2a, \mathrm{top}} \mid 0)$ in $\mathcal{N}_{\mathrm{BIG}}$ leaves the $5 \times 6$ matrix $\mathcal{H} := \bigl(\begin{smallmatrix} \widetilde{P}_{2b, 2a} & Q_{2b, 1L} \\ R_{2a, \mathrm{bot}, 1} & 0 \end{smallmatrix}\bigr)$ with $\ncrk(\mathcal{H}) \ge 5$, and covering column $Q_{21, L}$ in $\mathcal{M}$ leaves the $6 \times 5$ matrix $\mathcal{H}' := \bigl(\begin{smallmatrix} \widetilde{P}_{2a, 1} & Q_{2a, 1R} \\ R_{1, \mathrm{top}} & 0 \end{smallmatrix}\bigr)$ with $\ncrk(\mathcal{H}') \ge 5$;
  \item $\crk(R_{2a, \mathrm{bot}, 1}) = 2$ and $\crk(Q_{2a, 1R}) = 2$, $\ker^{\mathrm{left}}(Q_{12}) = \overline{F}(t, x, y) \cdot R_{1, \mathrm{top}}$, and $\ker(R_{2b, \mathrm{bot}, 2}) = \overline{F}(t, x, y) \cdot Q_{2b, 1L}$.
\end{enumerate}

Expand $R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} \widetilde{P}_{2a, 1} Q_{12} = R_{2b, \mathrm{bot}, 2} (P_{2b, 2a} - A_1 R_{2a, \mathrm{top}})(P_{2a, 1} - Q_{2a, 1L} W_1) Q_{12}$ using the block identities from $(W R) Q \equiv 0$, $(W R) P Q \equiv 0$, and $(W R) P^2 Q \equiv 0$~\cite[Lemma~3.1(1)]{Tom26c}:
\begin{itemize}[leftmargin=2em]
  \item from $((W R) P Q)_{1, Q_{12}} \equiv 0$ and $P_{2b, 1} Q_{12} = Q_{2b, 1L} W_1 Q_{12}$, we obtain
  \[
    -R_{2a, \mathrm{top}} P_{2a, 1} Q_{12} = R_{1, \mathrm{top}} P_{1, 1} Q_{12} + R_{2b, \mathrm{top}} Q_{2b, 1L} W_1 Q_{12};
  \]
  \item from $((W R) P Q)_{2b, Q_{21, L}} \equiv 0$ and $R_{2b, \mathrm{bot}, 2} P_{2b, 1} = R_{2b, \mathrm{bot}, 2} A_1 R_{1, \mathrm{top}}$, we obtain
  \[
    -R_{2b, \mathrm{bot}, 2} P_{2b, 2a} Q_{2a, 1L} = R_{2b, \mathrm{bot}, 2} A_1 R_{1, \mathrm{top}} Q_{1, L} + R_{2b, \mathrm{bot}, 2} P_{2b, 2b} Q_{2b, 1L};
  \]
  \item from $((W R) Q)_{1, Q_{21, L}} \equiv 0$, we have $R_{1, \mathrm{top}} Q_{1, L} + R_{2a, \mathrm{top}} Q_{2a, 1L} + R_{2b, \mathrm{top}} Q_{2b, 1L} \equiv 0$.
\end{itemize}
Substituting into the expansion cancels all $A_1 (\cdots) W_1$ terms and gives
\[
  R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} \widetilde{P}_{2a, 1} Q_{12}
  = R_{2b, \mathrm{bot}, 2} \bigl(P_{2b, 1} P_{1, 1} + P_{2b, 2a} P_{2a, 1} + P_{2b, 2b} P_{2b, 1}\bigr) Q_{12}
  = \bigl((W R) P^2 Q\bigr)_{2b, Q_{12}} \equiv 0.
\]

Inside $\overline{F}(t, x, y)^5$, define $\mathcal{U} := \im(Q_{2a, 1R})$ ($\dim \mathcal{U} = 2$), $\mathcal{V} := \ker(R_{2a, \mathrm{bot}, 1})$ ($\dim \mathcal{V} = 5 - 2 = 3$), and $\mathcal{W} := \mathcal{U} + \im(\widetilde{P}_{2a, 1} Q_{12})$. Since $R_{2a, \mathrm{bot}, 1} Q_{2a, 1R} \equiv 0$ and $R_{2a, \mathrm{bot}, 1} \widetilde{P}_{2a, 1} Q_{12} \equiv 0$, we have $\mathcal{U} \subseteq \mathcal{W} \subseteq \mathcal{V}$, so $\dim \mathcal{W} \in \{2, 3\}$.
\begin{itemize}[leftmargin=2em]
  \item If $\dim \mathcal{W} = 2$, then $\im(\widetilde{P}_{2a, 1} Q_{12}) \subseteq \im(Q_{2a, 1R})$. Choose $2$ linearly independent vectors $z_1, z_2 \in \im(Q_{12}) \subseteq \overline{F}(t, x, y)^3$ (since $\crk(Q_{12}) = 2$). Then $R_{1, \mathrm{top}} z_j = 0$ and $\widetilde{P}_{2a, 1} z_j = -Q_{2a, 1R} y_j$ for some $y_j \in \overline{F}(t, x, y)^2$, so $\binom{z_1}{y_1}, \binom{z_2}{y_2}$ are $2$ linearly independent vectors in $\ker(\mathcal{H}')$. Since $\mathcal{H}'$ has $5$ columns, $\crk(\mathcal{H}') \le 5 - 2 = 3$, giving $\ncrk(\mathcal{H}') \le M_{F, 3}(3) = 4 < 5$, a contradiction.
  \item If $\dim \mathcal{W} = 3$, then $\mathcal{W} = \mathcal{V}$. By $R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} Q_{2a, 1R} \equiv 0$ and $R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} \widetilde{P}_{2a, 1} Q_{12} \equiv 0$, we have $R_{2b, \mathrm{bot}, 2} \widetilde{P}_{2b, 2a} w = 0$ for every $w \in \mathcal{V}$. For a basis $w_1, w_2, w_3$ of $\mathcal{V}$, we have $R_{2a, \mathrm{bot}, 1} w_j = 0$ and $\widetilde{P}_{2b, 2a} w_j = \lambda_j Q_{2b, 1L}$ ($\lambda_j \in \overline{F}(t, x, y)$), so $\binom{w_1}{-\lambda_1}, \binom{w_2}{-\lambda_2}, \binom{w_3}{-\lambda_3}$ are $3$ linearly independent vectors in $\ker(\mathcal{H})$. Since $\mathcal{H}$ has $6$ columns, $\crk(\mathcal{H}) \le 6 - 3 = 3$, giving $\ncrk(\mathcal{H}) \le M_{F, 3}(3) = 4 < 5$, a contradiction.
\end{itemize}
All cases reach a contradiction, proving $M_{F, 4}(11) = 16$.
\end{proof}

\subsection*{Open questions}
We close with four natural open problems.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item What is the exact unconstrained maximum $M(14) \in \{23, 24\}$, and can Lemma~\ref{lem:universal-comp} together with Theorem~\ref{thm:rank5-m11}(1) establish $M(18) \le 31$ and $M(19) \le 32$ (extending the saving of $3$ over $2 r - s_2(r)$ to a quarter of every dyadic block)?
  \item For constant-rank bordered linear matrices on $\PP^2_{\overline{F}}$ at $\delta = 2$ (Theorem~\ref{thm:border-dichotomy}(3)), is the excess $\ncrk(M) - (k_Q + k_R)$ always bounded above by $4$ (or by $2 \delta$ for general $\delta$), or do higher-rank vector bundles on $\PP^2$ produce arbitrarily large excess at fixed $\delta = 2$?
  \item Can the identity obtained from $(W R) P^2 Q \equiv 0$ in the proof of Theorem~\ref{thm:m4-11} be extended to arbitrary ranks $r$ to prove $M_{F, 4}(14) = 21$ (the $u = 1$ case missing from~\cite[Theorem~1.2(2)]{Tom26e}) or to lower the upper bound $\alpha_F(4) \le \frac{259}{162}$ further?
  \item Between the super-logarithmic lower bound of~\cite[Theorem~1.2(3)]{Tom26c} and the Catalan upper bound $2 r - M(r) = O(r / \log r)$ from the exterior spaces $X(p, 2 p + 1)$~\cite{DM18}, does $2 r - M(r)$ grow polynomially as $r^{\Omega(1)}$ (or match $\Theta(r / \log r)$)? In particular, can the doubling-recursion saving $2 r - s_2(r) - M(r)$ be shown to grow unboundedly with $r$, whereas $H_{17}^*(r)$ still saves at most $3$?
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{1}

\bibitem{DM18}
Harm Derksen and Visu Makam, \emph{On non-commutative rank and tensor rank},
  Linear Multilinear Algebra \textbf{66} (2018), no.~6, 1069--1084.

\bibitem{Fla62}
Harley Flanders, \emph{On spaces of linear transformations with bounded rank},
  J. London Math. Soc. \textbf{s1-37} (1962), no.~1, 10--16.

\bibitem{FR04}
Marc Fortin and Christophe Reutenauer, \emph{Commutative/noncommutative rank of
  linear matrices and subspaces of matrices of low rank}, S\'em. Lothar.
  Combin. \textbf{52} (2004), Art. B52f, 12 pp.

\bibitem{Har77}
Robin Hartshorne, \emph{Algebraic geometry}, Graduate Texts in Mathematics,
  vol.~52, Springer-Verlag, New York, 1977.

\bibitem{Har80}
\bysame, \emph{Stable reflexive sheaves}, Math. Ann. \textbf{254} (1980),
  no.~2, 121--176.

\bibitem{Tom26d}
Tejasvi~Singh Tomar, \emph{Improving the $5/3$ bound for $4$-dimensional matrix
  spaces, rank-$4$ rigidity, and sharper finite-field multilinear
  partition-rank bounds}, Zenodo 10.5281/zenodo.25468760; aiXiv 2612.07849;
  Hexagon 2612.05223, December 2026.

\bibitem{Tom26e}
\bysame, \emph{Krylov reductions, an upper bound below $8/5$ for
  $4$-dimensional matrix spaces, bilinear syzygies, and dimension-five
  non-commutative rank bounds}, Zenodo 10.5281/zenodo.25482901; aiXiv
  2612.08208, December 2026.

\bibitem{Tom26c}
\bysame, \emph{Super-logarithmic gaps for non-commutative rank,
  dimension-dependent bounds, and tightness of the multilinear partition-rank
  constant $2^d$}, Zenodo 10.5281/zenodo.25458155; aiXiv 2612.07834; Hexagon
  2612.04951, December 2026.

\end{thebibliography}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}